\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,margin=1.13in,headheight=14pt,headsep=18pt]{geometry}
\usepackage{xcolor}
\definecolor{navy}{RGB}{26,57,99}
\usepackage[unicode,colorlinks,linkcolor=navy,citecolor=navy,urlcolor=navy]{hyperref}
\hypersetup{pdfauthor={Jiahan Du},pdftitle={Oscillatory integral estimates for definite phases satisfying Bourgain's condition}}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,d}
\newcommand{\pc}{p_{\mathrm c}}
\newcommand{\supp}{\operatorname{supp}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\title[Definite phases satisfying Bourgain's condition]
{Oscillatory integral estimates for Positive Definite H\"ormander Operators satisfying Bourgain's condition}
\author{Jiahan Du}
\date{\today}

\begin{document}
\begin{abstract}
Let $n\ge3$ and consider the oscillatory integral operators
\[
 T^\lambda f(x)
 =\int_{\mathbb R^{n-1}}
   e^{i\lambda\phi(x/\lambda,y)}
   a_0(x/\lambda,y)f(y)\,dy,\qquad \lambda\ge1,
\]
Define
\[
 V(z,y)=\bigwedge_{j=1}^{n-1}
          \nabla_z\partial_{y_j}\phi(z,y).
 \qquad D=V(z,y)\cdot\nabla_z,
\]
Assume that the matrix $D\phi_{yy}$ is positive definite and that
Bourgain's condition
\[
D^2\phi_{yy}=\varkappa D\phi_{yy}
\]
holds for some smooth scalar function $\varkappa$. We prove that, for every $p>p_c:=2n/(n-1)$,
\[
 \|T^\lambda f\|_{L^p(\mathbb R^n)}
 \lesssim_{p,\phi,a_0}
 \|f\|_{L^p(\mathbb R^{n-1})}
\]
uniformly in $\lambda\ge1$. At the critical exponent, we prove
\[
 \|T^\lambda f\|_{L^{p_c}(\mathbb R^n)}
 \lesssim_{\varepsilon,\phi,a_0}
 \lambda^\varepsilon
 \|f\|_{L^{p_c}(\mathbb R^{n-1})}
\]
for every $\varepsilon>0$. This extends the Theorem of Guo, Wang and Zhang \cite[Theorem~1.3]{GWZ} to the full conjectured range.
\end{abstract}
\maketitle

\section{Introduction}

Let $n=d+1\ge3$. Consider the oscillatory integral
\[
 T^\lambda f(x)=\int_{\R^d} e^{i\lambda\phi(x/\lambda,y)}
               a_0(x/\lambda,y)f(y)\dd y,\qquad \lambda\ge1,
\]
where $a_0\in C^\infty_c(\R^n\times\R^d)$ and $\phi$ is a smooth real valued function. Write $z=x/\lambda$.
Assume that $D_z\phi_y$ has rank $d$ there. At fixed $y$ the level
sets of $z\mapsto\phi_y(z,y)$ are curves, which we call rays.
Locally choose a nonvanishing vector field $D$ tangent to the rays,
acting only on $z$. Our hypotheses are
\begin{equation}\label{eq:bc}
 D\phi_{yy}>0,\qquad D^2\phi_{yy}=\varkappa D\phi_{yy}
\end{equation}
for a scalar function $\varkappa$. The first condition is definite
curvature, after orienting the rays. The second is Bourgain's
condition \cite{GWZ}. Both are invariant under positive rescaling
of $D$.

Put $q=n/(n-1)$ and $\pc=2q$. We use the semiclassical normalization
\[
 \mathcal T_{h_0} f(z)=h_0^{-d/2}
       \int e^{i\phi(z,y)/h_0}a_0(z,y)f(y)\dd y,
 \qquad 0<h_0\le1 .
\]
Since $n/\pc=d/2$, the $L^{\pc}$ norms of $\mathcal T_{1/\lambda}f$
and $T^\lambda f$ agree.

\begin{theorem}\label{main}
Under the rank hypothesis and \eqref{eq:bc}, for every $\eps>0$,
\begin{equation}\label{eq:main}
 \|\mathcal T_{h_0} f\|_{L^{\pc}(\R^n)}
 \lesssim_{\eps,\phi,a_0} h_0^{-\eps}\|f\|_{L^{\pc}(\R^d)} .
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:interior}
For $\pc<p\le\infty$ one has
$\|T^\lambda f\|_{L^p(\R^n)}\lesssim_{p,\phi,a_0}\|f\|_{L^p(\R^d)}$
uniformly in $\lambda\ge1$.
\end{corollary}

We deduce the corollary in Section~\ref{sec:consequences} by the
$\eps$-removal argument of Guth, Hickman and Iliopoulou \cite{GHI}.
The same section gives a square-function estimate for a family of
quadratic waves with coefficients depending on the ray.

\subsection{The geometric question}
For $\phi(z,y)=z'\cdot y+z_n|y|^2/2$ the problem reduces to Fourier
extension for the paraboloid. Bourgain's examples \cite{Bou} show how
the behavior can change for variable coefficients. Guo, Wang and
Zhang \cite{GWZ} proved an obstruction to the restriction range
when Bourgain's condition fails and conjectured sufficiency when it
holds. Corollary~\ref{cor:interior} concerns the definite case of
that conjecture. We make no assertion for mixed signature.

The distinction between an affine parameter on each ray and one
simultaneous change of coordinates for all rays is important here.
For example, consider Nadjimzadah's phase \cite[Example~1.24 and
Proposition~1.25]{Nad} near $(X,t,y)=(0,1,0)$,
\[
 \phi(X,t,y)=X'\cdot y'+\tfrac12 t^2|y'|^2
                         +\log\sec(ty_d+X_d).
\]
Writing $b=\phi_y$ gives
\[
 b_d=t\tan(ty_d+X_d),\qquad
 \phi_{yy}=t^2I+b_d^2e_de_d^{\mathsf T}.
\]
Thus $t^2$ is an affine parameter for the Hessian at fixed $(y,b)$,
although no local diffeomorphism straightens all the rays. The
projective geometry of these families is studied in \cite{Paths}.

\subsection{Structure of the proof}
The starting point is the Gaussian current used by OpenAI in the
Euclidean local smoothing problem \cite{OAI}. We need two properties
of the Euclidean construction. The first is an integration formula for
a determinant, the second a cancellation for a wave kernel. In the
curved setting we preserve the first exactly and estimate the error
in the second relative to the energy being bounded.

\smallskip
\noindent\emph{The lift.}
Bourgain's condition gives coordinates $(b,T)$ at fixed $y$ with
$\phi_{yy}=A(y,b)+TB(y,b)$. After an affine change of $T$, the
fields for varying $y$ at fixed observation point have the form
\[
 L_i=\partial_{y_i}+(A_i+TB_i)\cdot\partial_b+J_i\partial_T ,
\]
where $A_i,B_i$ are columns and $J_i$ is independent of $T$.
In Section~\ref{sec:geometry} we use their commutation to construct
a family of involutive distributions parametrized by the Riemann sphere on
\[
 (T,\tau,b,y,\eta)\in\R\times\mathbb C^\times\times(\R^d)^3 .
\]
The resulting exterior derivatives $d_0,d_1$ anticommute. Their
product gives two matrix Hessians $H,H_0$ acting on different
weights. The integration formula for these Hessians is exact.
For a smooth phase we construct the distributions from analytic
fields agreeing with the original fields to high finite order.
Only the geometric coefficients are replaced in this step.

\smallskip
\noindent\emph{The energy inequality.}
Write $A:B=\operatorname{Re}\operatorname{tr}(AB)$ for the pairing
of hyperhermitian matrices. Given a positive matrix field $\mathcal A$
and a scalar test $\psi>0$ with $\Omega=H_0\psi>0$, set
$\mu=\mathcal A:\Omega$. On a domain $U=\{\rho<0\}$ in the lift
we solve
\[
 \Omega:\operatorname{cof}(Hu)=\mu,\qquad u|_{\partial U}=0 .
\]
The essential feature of this choice is that the same density $\mu$
appears in the interior energy and the adjoint calculation. In the
notation of Section~\ref{sec:qdir}, the inequality is
\[
 \frac1q\int_U(-u)\mu\dd V
 \le \int_U(-u)|H^*(\psi\mathcal A)-\mu|\dd V
 +\frac1q\int_{\partial U}
      \psi\,\frac{(N^*\mathcal A N)^q}{J_\rho^{1/d}}\dd S_\rho .
\]
Here $u\le0$, $N$ is the conormal, $J_\rho$ is its contraction
against the cofactor of $H\rho$, and $dS_\rho=\delta(\rho)dV$.
The proof uses the cone of order $n-1$, where $\det Hu$ may be
negative.

\smallskip
\noindent\emph{The two ends of the integral.}
After localization let $h$ denote the new semiclassical parameter.
For $r=|\tau|$ the Gaussian transform uses widths
$\delta=(h/r)^{1/2}$ in the input and $W=(hr)^{1/2}$ in the output.
Their product is $h$. We take $h^{1-a}\lesssim r\lesssim h^{-1+a}$
with $a>0$ small. Section~\ref{sec:qwave} constructs a positive
semidefinite $\mathcal A$ from the transform. For the flat phase
$H^*(\psi\mathcal A)=\mathcal A:H_0\psi$ before truncation.
For a curved phase we subtract the entire leaf through the point
of comparison before rescaling. This gives a small relative error
in the identity, with a negligible additive remainder.

At the small end the energy dominates the observed $L^{2q}$ mass.
At the large end the boundary integral is bounded by convolution
against the squared input. Section~\ref{sec:qwall} supplies a domain
and a test that separate these two estimates. We combine them
in Section~\ref{sec:closing}, where the powers of the large radius
cancel precisely at $q=1+1/d$.

\subsection{Conventions}
All constructions are local on slightly enlarged coordinate patches.
The constants in $\lesssim$ may depend on these patches and finitely
many smooth bounds. We write $\ell=1+|\log h|$ and use $\ell^C$ for
a fixed power which may change between occurrences. For each fixed
$a>0$ all such powers are $o(h^{-a})$. Matrices are indexed from $0$
to $d$ when the first row represents the $T,\tau$ variables.
A star denotes quaternionic conjugate transpose. We use $\mathbf i$,
$\mathbf j$, $\mathbf k$ for the quaternion units and $i$ for the
ordinary complex unit.

\section*{Acknowledgment}
The proof was obtained using ChatGPT 6.3 Astra.

\section{The geometric lift}\label{sec:geometry}

There are two analytic continuation problems in this section.
First we match finite jets of a smooth family of commuting fields by
analytic fields with the same affine dependence on $T$. We then
transport in the complex label variables to construct a family of
involutive distributions. The two constructions use separate complex
parameters, $T$ in Lemma~\ref{lem:jets} and $\lambda$ in
Lemma~\ref{lem:lift-coframe}. The oscillatory integrals always use
the original real phase.

\subsection{Normal form and analytic realization}\label{sec:realize}

Write $b=\phi_y$, $M=\phi_{yy}$ and initially $T=\operatorname{tr}M$.
At fixed $y$ the pair $(b,T)$ gives coordinates since $DT>0$ and
$D_z b$ has full rank. By
\eqref{eq:bc}, $D(DM/DT)=0$, whence
\[
 M=A(y,b)+TB(y,b),\qquad B>0 .
\]
Writing $M_i$ for the $i$th column, differentiation in $y_i$ at fixed
$z$ is given by
\[
 L_i=F_i+c_i\partial_T,\qquad
 F_i=\partial_{y_i}+M_i\cdot\partial_b .
\]
Apply $[L_i,L_j]=0$ to $b$, multiply by $B^{-1}$ and trace in $j$ to get
\[
 (d-1)c_i=-\sum_j [B^{-1}(F_iM_j-F_jM_i)]_j .
\]
Thus $c_i$ is quadratic or lower in $T$ since $d\ge2$, and the
commutators vanish polynomially for all $T$.

\smallskip\noindent\textit{Normalizing the affine parameter.} Following the construction in the appendix to \cite{Paths}, we arrange that $c_i$ is independent
of $T$. Center $y,b$ at zero. Write $v=1/T$. Near $v=0$ normalize the $b$
components of the fields to the identity, obtaining, for $K=(B+vA)^{-1}$,
\[
 \widetilde L_j=\partial_{b_j}
  +v\sum_i K_{ij}\partial_{y_i}
  -v^3\sum_i c_i(y,b,1/v)K_{ij}\partial_v .
\]
These fields are smooth and commute by involutivity and their
constant $b$ components. Let $(Y,V)$ be the values of $(y,v)$ on
following their common leaf to $b=0$. Then
$V=k(y,b)v+k_2(y,b)v^2+O(v^3)$, with $k>0$ near $b=0$.
Since $1/V=T/k-k_2/k^2+O(v)$ is a first integral, the polynomial
$L_i(T/k-k_2/k^2)$ is bounded at infinity. Indeed the remainder is
$v$ times a smooth function and $L_i v=O(1)$. It follows that the
new parameter $T/k-k_2/k^2$ has derivative independent of $T$.

Rename this parameter $T$ and translate it to vanish at the center.
Subtract a polynomial of degree at most two in $y$ from $\phi$ and make
a linear change of $y$ with the dual change of $b$. We now have
\begin{equation}\label{eq:lift-fields}
 L_i=\partial_{y_i}+M_i\cdot\partial_b+J_i(y,b)\partial_T,
 \qquad M=A+TB,\quad A(0,0)=0,\quad B(0,0)=I .
\end{equation}
Here definiteness allows us to normalize $B$ to $I$ at the center.
This is the normalization used for the real Gaussian in
Section~\ref{sec:qwave}. Recomputing $(Y,V)$ gives $Y=y+O(v)$ and $V=v+O(v^3)$, since the
last coefficient of $\widetilde L_j$ is now $O(v^3)$.

\begin{lemma}\label{lem:jets}
For each finite $m$ there are real analytic replacements for $A,B,J$
with the same $m$-jets at the origin for which the fields
\eqref{eq:lift-fields} commute. Analytic radii and bounds are uniform
on compact normalized families for fixed $m$. No symmetry of the
replacements is asserted.
\end{lemma}

\begin{proof}
Consider the first integrals $(X,S)$ obtained by following the
$L_i$ to $y=0$, and $(Y,V)$ as above. Take formal Taylor series in
$(y,b)$. The coefficients of the first pair are polynomials in $T$,
and those of the second are polynomials in $v$. Indeed repeated
differentiation at zero flow length uses only the field jets there,
and $(B+vA)^{-1}$ has constant term $I$ in $(y,b)$.

The transition $(Y,V)=G_\infty(X,S)$ is given by evaluating the
second pair at $y=0,b=X,v=1/S$. This formal identity over Laurent
polynomials in $T$ follows from uniqueness in the equations
$L_i f=0$, recursively in $y$ with the prescribed data at $y=0$.
Since $Y_b=-vI$ at the center, the transition begins with
\[
 Y=-X/S+O(X^2),\qquad V=1/S+O(X).
\]
Truncate $G_\infty$ at degree $m+2$ in $X$ to obtain $G$.
We seek holomorphic pairs on the interior and exterior of the unit
circle in $T$, matching by $G(X,S)=(Y,V)$, with
\[
 X(0)=\beta,\qquad Y(\infty)=y,\qquad V=1/T+O(T^{-3}).
\]
For zero data use $(0,T)$ and $(0,1/T)$. Work in the Laurent algebra
$\|\sum a_j T^j\|_\sigma=\sum |a_j|\sigma^{|j|}$, $\sigma>1$
close to one, so the two disks overlap. Mode projections are bounded
and the matching map is analytic since $S$ is near the invertible
element $T$. Its derivative in the free modes is invertible. In the
first row $-\dot X/T$ gives powers $\ge0$ and $-\dot Y$ powers $<0$.
After subtracting the known $\dot X$ term in the second row,
$-\dot S/T^2$ gives powers $\ge-2$ and $-\dot V$ powers $\le-3$.
All these splittings have bounded inverses.

The analytic implicit function theorem gives the pairs, real on the
real axis by uniqueness. Choose $\beta$ to be the Taylor polynomial
of the original $X(0)$ in $(y,b)$ to degree $m+2$. The resulting
pairs agree with the formal pairs through that order by uniqueness
at each degree, since $X$ has zero constant term in $(y,b)$.

For either pair $F$ solve
\[
 F_b m_i+F_T j_i=-F_{y_i}.
\]
On slightly smaller overlapping disks the system is invertible
at finite $T$ by continuity from the central data. Indeed $(F_b,F_T)$
there is the identity on the inside and block triangular with
diagonal $-I/T,-1/T^2$ on the outside. Near infinity multiply the
$V$ row by $T^2$ and solve for $(m_i/T,j_i)$. The rescaled system
extends holomorphically to infinity, since $Y_T=O(T^{-2})$,
$V_{y,b}=O(T^{-3})$ and $V_T=-T^{-2}+O(T^{-4})$. Its limiting
matrix is block lower triangular with diagonal blocks $\lim TY_b$
and $-1$, the former close to $-I$ by continuity.
The solutions agree on the overlap by invertibility of $DG$.
Hence $m_i,j_i$ are entire, with $m_i=O(T)$ and $j_i=O(1)$ at
infinity. They have the required form by Liouville's theorem.
The resulting fields span the kernel of $dF$ and their brackets
have zero $y$ components, so they commute. Differentiation has
cost only one jet. Uniformity follows from the finite jet
construction, the bounded splitting above and compactness.
\end{proof}

Apply Lemma~\ref{lem:jets} and then replace $(y,b)$ by
$(\nu_0 y,\nu_0 b)$, leaving $T$ unchanged. In the rescaled fields
the last coefficient is $\nu_0 J(\nu_0 y,\nu_0 b)$. Thus $A,B-I,J$
are $O(\nu_0)$ with fixed derivatives in both systems, also in a fixed
complex neighborhood for the analytic one. Their differences are
$O(\nu_0^m)$ with any fixed number of derivatives, by Taylor's
theorem and the chain rule.

\subsection{A family of involutive distributions}

Use the analytic fields in the rest of this section. On the region
\[
 (T,\tau,b,y,\eta)\in\R\times\mathbb C^\times\times(\R^d)^3,\qquad
 r=|\tau|,\quad |T|\le C(1+r),\quad (1+r)|\eta|\le c
\]
take $y,b$ in fixed inner patches and $c$ sufficiently small depending
on $C$. A coframe in triples means $n$ rows
$(\alpha,\Re\beta,\Im\beta)$ with $\alpha$ real and $\beta$ complex.

\begin{lemma}\label{lem:lift-coframe}
There is a real analytic coframe in triples such that the kernels of
$\theta_\lambda=\beta+2\lambda\alpha-\lambda^2\bar\beta$ are
involutive for every $\lambda\in\mathbb{CP}^1$, using the leading
coefficient at infinity. At $\eta=0$ one has
\begin{equation}\label{eq:zerocof}
 \alpha=(dT-Jdy,db-Mdy),\qquad
 \beta=(d\tau,-\tau B(dy+i\,d\eta)).
\end{equation}
For $M=TI$, $J=0$ the rows $(\alpha,\beta)$ everywhere are
\begin{equation}\label{eq:flatcof}
 (dT,d\tau),\quad (dX+y\,dT,dP+y\,d\tau),
 \qquad X=b-Ty,\quad P=-\tau(y+i\eta).
\end{equation}

Let $(b_c(y),T_c(y))$ be the real leaf through a center with $r=r_c$.
Use the coordinates
\begin{equation}\label{eq:zoom}
 y=y_c+l v,\quad \eta=l w,\quad
 b=b_c(y)+r_c l x,\quad T=T_c(y)+r_c t,\quad \tau=r_c s .
\end{equation}
For $0<l\le l_0=c_0/(1+r_c)$, $c_0$ sufficiently small, divide
the pulled-back rows by $E=\operatorname{diag}(r_c,r_c l I_d)$.
The resulting coframe differs from \eqref{eq:flatcof} in the
variables $(t,s,x,v,w)$ by $O_C(\nu_0(1+|w|))$ with all fixed
derivatives for $x,t,v$ in a fixed small ball, $|s|$ near one and
$l|w|\le c/(1+r_c)$.
\end{lemma}

\begin{proof}
Write $P_{y,U}$ for transport of $(T,b)$ along the commuting fields
from label $y$ to $U$. It is a local holomorphic cocycle. Use the
Laurent algebra of Lemma~\ref{lem:jets} in a new variable $\lambda$,
with $f^\#(\lambda)=\overline{f(-1/\bar\lambda)}$.
Put $U_\pm=y\pm i\eta$. Seek a function $Z=(Q,p)$ of mean $(T,b)$
such that $Z_\pm=P_{y,U_\pm}Z$ extend to the interior and exterior
disks respectively, with prescribed principal parts
$(\tau/(2\lambda),0)$ and $(-\bar\tau\lambda/2,0)$. At $\eta=0$,
\[
 Z=(T+R_\lambda,b),\qquad
 R_\lambda=(\tau/\lambda-\bar\tau\lambda)/2.
\]
The derivative of the negative modes of $Z_+$ and positive modes of
$Z_-$ in the nonconstant modes of $Z$ is then the identity. Thus
the implicit function theorem gives a unique nearby solution, with
$Z^\#=Z$ by symmetry. Uniform domains are justified below.

Let $\mathcal M(y,Q,p)$ have first row $J(y,p)$ and remaining
rows $M(y,p,Q)$. Put
\[
 \omega_c=dZ-\mathcal M(y,Z)\,dy,\qquad
 \omega_\pm=dZ_\pm-\mathcal M(U_\pm,Z_\pm)\,dU_\pm .
\]
Here $d$ acts only in the manifold variables. Differentiating the
transport at both endpoints gives $\omega_\pm=P'_\pm\omega_c$,
where $P'_\pm$ differentiates in the transported variables.
Find a matrix $D$ of mean $I$ such that $D(P'_\pm)^{-1}$ extend
holomorphically over their respective disks. Again the derivative
of the forbidden modes in the nonconstant modes of $D$ is the
identity at $\eta=0$, giving $D^\#=D$ near $I$. As the
$\omega_\pm$ have at most simple poles at their respective ends,
\[
 D\omega_c=D(P'_\pm)^{-1}\omega_\pm
   =\alpha+\tfrac12(\lambda^{-1}\beta-\lambda\bar\beta).
\]
On the annulus $\theta_\lambda=2\lambda D\omega_c$, so its kernel is
involutive by pullback of the Frobenius equations for
\eqref{eq:lift-fields}. Once the coframe is invertible the rows have
rank $n$ everywhere, and the Frobenius equations extend polynomially
in $\lambda$.

Differentiating the matching equations at $\eta=0$ gives
\eqref{eq:zerocof}. In particular the negative part of $dp$ in an
$\eta$ variation is $-i\tau B\,d\eta/(2\lambda)$, with no negative
part in $dQ$ for this variation. For the flat fields, $D=I$,
$Q=T+R_\lambda$ and $p=b-i(\tau/\lambda+\bar\tau\lambda)\eta/2$,
giving \eqref{eq:flatcof}.

To verify uniformity, first take $l=l_0$ in \eqref{eq:zoom}.
Writing $\Delta F=F(y,b)-F(y,b_c(y))$, the transformed fields
have coefficients
\[
 M'=tB(y,b)+\frac{\Delta A+T_c(y)\Delta B}{r_c},
 \qquad J'=\frac l{r_c}\Delta J.
\]
These differ from $tI,0$ by $O_C(\nu_0)$ in a fixed complex
neighborhood. Indeed $|T_c(y)|\lesssim_C1+r_c$ and the $b$ displacement
of the leaf is $O_C(c_0)$ by the flow equations. Each difference
in the numerators contains the factor $r_c l$ and $l(1+r_c)=c_0$.

Both matching problems commute with this change of coordinates.
At each label the transported variables undergo an affine change
with linear part $E$. The added leaf values affect only the means.
Thus $P'_\pm,D$ transform by conjugation by $E$, and $\omega_c$
and the coframe by left multiplication by $E$. In normalized
coordinates the implicit function theorems now apply uniformly
near $w=0$ for $|s|$ near one. Indeed the transport is analytic on
a fixed enlargement of the annular data, by the bounds just obtained
and the affine dependence on $t$. Its convergent power series act
on the Laurent algebra. The spatial components on the two disks
remain in the chart and the disk multipliers remain close to $I$
by their mode restrictions. The normalized coframe is within
$O_C(\nu_0)$ of the flat one with fixed derivatives by analytic
dependence. This proves invertibility. The local solutions agree
on overlaps by uniqueness at $\eta=0$ and continuation along radial
segments in $\eta$.

Finally, if $l=\kappa l_0$ with $0<\kappa\le1$, the change to the
preceding coordinates is $(x,v,w)\mapsto\kappa(x,v,w)$, with $t,s$
unchanged. Only the spatial rows are then divided by $\kappa$.
The potentially singular coefficients of $dt,d\Re s,d\Im s$ in
these rows vanish at $w=0$ by \eqref{eq:zerocof} for both coframes.
The mean value theorem bounds their difference after division by
$O_C(\nu_0 |w|)$. The same argument applies after differentiation
in the unchanged variables, while each other derivative supplies a
factor $\kappa$. This proves the estimate.
\end{proof}

\subsection{Exterior calculus and the Hessians}\label{sec:lift-calculus}

Let $(E_{j0},E_{j1},E_{j2})$ be the dual triples and put
$E_{j\pm}=E_{j1}\pm iE_{j2}$. The kernel $\mathcal K_\lambda$ of
$\theta_\lambda$ has the ordered frame
\[
 D_{j1}=E_{j0}-\lambda E_{j-},\qquad
 D_{j2}=E_{j+}+\lambda E_{j0}.
\]
Near infinity divide these vectors by $\lambda$ and the conormal
frame by $\lambda^2$. Identify forms on $\mathcal K_\lambda$ by
components in the displayed frame, using $a,b$ for combined indices.

\smallskip\noindent\textit{Weights and differentials.} For a scalar of weight $w\in\frac1n\mathbb Z$ define
\[
 \mathcal L_{D_a}\theta_\lambda=C_a\theta_\lambda,\qquad
 \nabla_{D_a} f=D_a f+w\operatorname{tr}(C_a)f .
\]
Involutivity implies that each Lie derivative in the first identity
is conormal, which defines $C_a$. The connection
is linear over functions in the vector argument since
$\theta_\lambda(D_a)=0$. At weight one it is Lie differentiation
on the generator $\Theta_\lambda=\bigwedge_j\theta_\lambda^j$ of
the conormal determinant. It is therefore flat along the kernel
by the commutator identity for Lie derivatives. The curvature for
other weights scales by $w$, so the scalar formula suffices without
taking roots of a line bundle.

Use the associated exterior differential $d^{(\lambda)}$ along
$\mathcal K_\lambda$. For instance, writing
$[D_a,D_b]=\sum_c c^c_{ab}D_c$, we have
\[
 (d^{(\lambda)} f)_a=\nabla_{D_a}f,\qquad
 (d^{(\lambda)} u)_{ab}=\nabla_{D_a}u_b-\nabla_{D_b}u_a
                        -\sum_c c^c_{ab}u_c .
\]
In all degrees it squares to zero and satisfies the graded product
rule with weights adding. The $c^c_{ab},C_a$ are holomorphic on the
finite plane and become $c^c_{ab}/\lambda,C_a/\lambda$ in the
frames at infinity. They are thus affine in $\lambda$. Consequently
\[
 d^{(\lambda)}=d_0+\lambda d_1,\qquad
 d_0^2=d_1^2=d_0d_1+d_1d_0=0 .
\]

\smallskip\noindent\textit{Stokes' formula.} Let $dV$ be the volume of the ordered coframe triples. For a form
$u$ of weight one any ambient extension $\widetilde u$ gives the
same $\widetilde u\wedge\Theta_\lambda$ since the ambiguity lies
in the conormal ideal. For degree $2n$ and coefficient $f$ the
result is $i^n f\,dV$, independently of $\lambda$. Indeed
$(D_{j1},D_{j2},E_{j-})$ has determinant $-2i$ in one triple
and $\theta_\lambda^j(E_{j-})=2$.
Choose an ambient one-form $\gamma$ with
$\gamma(D_a)=\operatorname{tr}C_a$. Then
$d\Theta_\lambda=\gamma\wedge\Theta_\lambda$ by contraction with
each $D_a$ and Cartan's formula, since a conormal form of degree
$n+1$ vanishes. Hence
\[
 d(\widetilde u\wedge\Theta_\lambda)
   =(d\widetilde u+\gamma\wedge\widetilde u)\wedge\Theta_\lambda
   =\widetilde{d^{(\lambda)}u}\wedge\Theta_\lambda .
\]
For compactly supported $u$ of degree $2n-1$, integration and
comparison of coefficients give Stokes' formula separately for
$d_0,d_1$ in total weight one.

\smallskip\noindent\textit{Quaternionic structure.} Represent a quaternion by
\[
 x+\mathbf i u+\mathbf j v+\mathbf k w\longmapsto
 \begin{pmatrix}x-iw&-u+iv\\u+iv&x+iw\end{pmatrix}.
\]
Identify a hyperhermitian matrix with the two-form whose skew
matrix is its complex representation multiplied on the right by
the block diagonal matrix with blocks
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
Thus $gg^*$ is the wedge of the two columns representing $g$.
For a real covector $\xi$ put
\[
 V(\xi)_j=\xi(E_{j0})+\mathbf i\xi(E_{j1})+\mathbf j\xi(E_{j2}).
\]
The first-order symbols of $d_0,d_1$ on functions are precisely
the two columns of $V(\xi)$. The symbol of $d_0d_1$ therefore
sends $\xi\otimes\xi$ to $V(\xi)V(\xi)^*$. The map $V$ is injective
and its range contains the real coordinate vectors, so the symbol
takes positive definite Hessians to positive definite matrices.

To see reality also in lower orders, let $\mathcal J$ act by
conjugation on scalars, by $(z_1,z_2)\mapsto(-\bar z_2,\bar z_1)$
on pairs of one-form components and multiplicatively on wedges.
For $\lambda'=-1/\bar\lambda$,
\[
 D_{j1}(\lambda)=-\lambda\overline{D_{j2}(\lambda')},\qquad
 D_{j2}(\lambda)=\lambda\overline{D_{j1}(\lambda')},\qquad
 \theta_\lambda=-\lambda^2\overline{\theta_{\lambda'}} .
\]
This change of basis is constant on the manifold, so it intertwines
the trace connections. Evaluating a $k$-form and its exterior
differential gives respective factors $\lambda^k$ and
$\lambda^{k+1}$, including in the bracket terms. Thus
$d^{(\lambda)}\mathcal J=\lambda\mathcal J d^{(\lambda')}$, or
$\mathcal Jd_0=d_1\mathcal J$ and $\mathcal Jd_1=-d_0\mathcal J$.
It follows that $\mathcal J$ commutes with $d_0d_1$. Its fixed
two-forms are exactly the hyperhermitian matrices by the block
formula above.

From now on a top form of weight one and coefficient $f$ represents
$f\,dV/n!$. The $n$th power of a matrix form of weight $1/n$ thus
represents its Moore determinant times $dV$. This follows by
diagonalization since quaternionic unitaries have complex determinant
one. The same diagonalization gives the norm bounds for lower powers.

\smallskip\noindent\textit{Change of frame and volume.} Write $H=d_0d_1$ on weight $1/n$ and $H_0=d_0d_1$ on weight zero.
In Cartesian triples both reduce to the same constant coefficient
Hessian. Multiplying the coframe rows by a real matrix $S$ of
constant positive determinant leaves the trace connection unchanged
and transforms each family of kernel vectors by $S^{-\mathsf T}$.
Thus on the same scalar input the Hessians transform by
$G\mapsto S^{-\mathsf T}GS^{-1}$. This applies in particular to
the variable shear of determinant one in \eqref{eq:flatcof}.

In \eqref{eq:zoom} the normalized Hessian is consequently $EHE$
on pulled-back inputs, and the volume pulls back to $(\det E)^3$
times the normalized volume. At $l=l_0$ the normalized volume is
comparable to coordinate volume, while the coordinate Jacobian is
$r_c^3(r_c l)^d l^{2d}$. Therefore
\[
 dV\asymp r^{2d}\dd T\dd^2\tau\dd b\dd y\dd\eta .
\]
The coefficients of the two Hessians use only the coframe, its
inverse and their first two derivatives. At $l=\sqrt{h/r_c}$ with
$(1+r_c)l\lesssim h^{a/2}$, $|w|\lesssim\ell=1+|\log h|$ and
$\nu_0=h^a$, Lemma~\ref{lem:lift-coframe} gives errors
$O(h^a\ell^C)$ with fixed derivatives from the normalized flat
coefficients and volume. Indeed the flat inverse has polynomial
growth in $|w|$ for $|s|$ near one.

Finally, using the original smooth leaf in \eqref{eq:zoom} costs
$O(\nu_0^m h^{-C})$ in fixed derivatives for
$h/3\lesssim r_c\lesssim h^{-1}$ and $l\gtrsim h$, with $C$
independent of $m$. On label segments of length $O((1+r_c)^{-1})$
the equations in $(b,T/(1+r_c))$, parametrized on a unit interval,
have bounded coefficients with differences $O(\nu_0^m)$.
The same bounds hold for the flows by differentiation. Undoing
the scalings costs only fixed powers of $h^{-1}$, which can be
absorbed by taking $m$ large.

\section{A Hessian inequality on the lifted domain}\label{sec:qdir}

The exponent $q=n/(n-1)$ will arise from optimizing a boundary
integral. In the interior we prescribe one contraction of the
cofactor of a Hessian. Its determinant may change sign. The key
is the one-sided estimate \eqref{eq:qdir-gap} below.

Let $U=\{\rho<0\}$ be a smoothly bounded, relatively compact
coordinate domain in dimension $3n$, with $d\rho\ne0$ on
$\partial U$. We use the exterior calculus of the preceding section,
writing $H=d_0d_1$ on weight $1/n$ and $H_0=d_0d_1$ on weight zero.
In the fixed trivialization,
\[
 Hu=\Pi_x(D^2u)+P_x(Du)+S_xu,\qquad
 \Pi_x(\xi\otimes\xi)=V_x(\xi)V_x(\xi)^*,
\]
where $V_x$ is injective, $\Pi_x(I)>0$, and the coefficients
are smooth up to the boundary. We use the real pairing
$A:B=\operatorname{Re}\operatorname{tr}(AB)$, the Moore determinant,
and its differential $Y:\operatorname{cof} X=D\det(X)[Y]$.
The adjoint $H^*$ is taken with respect to $dV$. Put
\[
 N=V(d\rho),\qquad
 J_\rho=N^*\operatorname{cof}(H\rho)N
       =|N|^2\det\big((H\rho)|_{N^\perp}\big).
\]
Write $\delta(\rho)dV$ for the boundary measure obtained by
disintegrating $dV$ with respect to $\rho$ at zero, and set
\[
 \mathcal B(\eta,A)=\frac{1}{q}\int_U\delta(\rho)\,\eta\,
                 \frac{(N^*AN)^q}{J_\rho^{1/d}}\,dV,
 \qquad d=n-1.
\]
For a hyperhermitian matrix let $\sigma_j$ be the $j$-th elementary
symmetric function of its eigenvalues, $\sigma_0=1$, and put
$\Gamma_k=\{\sigma_1>0,\ldots,\sigma_k>0\}$.

\begin{proposition}\label{prop:qdir}
Assume $H\rho>0$ and $He<0$ on $\overline U$ for a smooth
positive section $e$. Let $\Omega>0$ of weight zero and $A\ge0$ be smooth
hyperhermitian matrices on $\overline U$ with $\mu=A:\Omega>0$.
The Dirichlet problem
\begin{equation}\label{eq:qdir-equation}
 \Omega:\operatorname{cof}(Hu)=\mu,\qquad
 \widehat H u:=\Omega^{-1/2}(Hu)\Omega^{-1/2}\in\Gamma_{n-1},
 \qquad u|_{\partial U}=0
\end{equation}
has a unique continuous admissible viscosity solution. Comparison
holds for bounded sub- and supersolutions with ordered boundary
values, and $C\rho\le u\le c\rho$ for some $C\ge c>0$.

If $\Omega=H_0\psi$ with $\psi\ge0$ smooth, then
\begin{equation}\label{eq:qdir-energy}
 \frac1q\int_U(-u)\mu\,dV
 \le \int_U(-u)\big|H^*(\psi A)-\mu\big|\,dV+\mathcal B(\psi,A).
\end{equation}
More generally, $\operatorname{cof}(Hu)dV$ is defined by local
smooth approximation as a finite matrix measure $R$ in $U$,
closed under both differentials as a current, with
$\Omega:dR=\mu\,dV$. For every smooth $\eta\ge0$ on $\overline U$,
\begin{equation}\label{eq:qdir-ineq}
 \frac1n\int_U u\,H_0\eta:dR
 \le \int_U u H^*(\eta A)\,dV+\mathcal B(\eta,A).
\end{equation}
\end{proposition}

Indeed \eqref{eq:qdir-energy} follows from \eqref{eq:qdir-ineq}
with $\eta=\psi$ by subtracting $\int_U u\mu\,dV$ from both sides.
We first prove the inequality for smooth solutions on a patch.
We then construct the solution and justify the local approximation.
All regularity estimates in this section concern fixed smooth data.
Their constants do not enter \eqref{eq:qdir-energy}.

\subsection{The determinant and the boundary term}

Let $k=n-1$ and $f=\mu/\det\Omega$ throughout this section. Comparing coefficients of $t$
in $\det(Hv+t\Omega)=(\det\Omega)\det(\widehat H v+tI)$ reduces
the equation to $\sigma_k(\widehat H v)=f$. We recall the cone
facts used below. For a hyperhermitian $X$,
\[
 \sigma_j(X+tI)=\frac{1}{(n-j)!}\partial_t^{n-j}\det(X+tI)
 =\sum_{i=0}^j\binom{n-i}{j-i}\sigma_i(X)t^{j-i}.
\]
Its roots are real, all negative precisely on $\Gamma_j$.
In particular $\sigma_j$ vanishes on $\partial\Gamma_j$.
By G{\aa}rding's theorem \cite[Corollary~2.13]{HL}, $\Gamma_j$
is convex and $\sigma_j^{1/j}$ is concave there. For $|z|=1$,
\[
 \sigma_j(X+tzz^*)=\sigma_j(X)+t\,\sigma_{j-1}(X|_{z^\perp}),
\]
by expansion in a unitary frame starting with $z$. If $X\in\Gamma_j$
and $j\ge2$, the compression belongs to $\Gamma_{j-1}$.
Indeed the roots of its characteristic polynomial interlace those
of $X$ and interlacing persists after $n-j$ differentiations.
For the latter fact, if $p,g$ are monic of consecutive degrees in
strict interlacing order with $\deg p>\deg g$, then $g/p$ has
positive residues. Thus $g'/p<0$ at the roots of $p'$, so $g'$
alternates sign there. The weak case follows by continuity.
Consequently $D\sigma_j(X)>0$ on $\Gamma_j$ and adding a positive
semidefinite matrix preserves the cone and increases $\sigma_j$
weakly.

Let $v$ be a smooth admissible solution on a patch of $\overline U$
vanishing on the part of $\partial U$ in the patch. Set
\[
 X=\widehat H v,\qquad A'=\frac{\Omega^{1/2}A\Omega^{1/2}}{\det\Omega},
 \qquad \mathcal E(v)=A:Hv-\det Hv .
\]
We have $\operatorname{tr}A'=f=\sigma_{n-1}(X)$. Write
$\lambda_1\le\cdots\le\lambda_n$ for the eigenvalues of $X$.
All entries of $\lambda'=(\lambda_2,\ldots,\lambda_n)$ are positive
since $\partial_t\det(X+tI)$ has only negative roots. Hence
\begin{equation}\label{eq:qdir-gap}
 \frac{\mathcal E(v)}{\det\Omega}
 = A':X-\det X
 \ge \lambda_1 f-\det X
 =\lambda_1^2\sigma_{n-2}(\lambda')\ge0 .
\end{equation}

For integration by parts let $W$ be a product of $l$ Hessians and
$M$ a smooth test form of degree $2(n-l-1)$ and weight $(n-l-1)/n$
supported in the patch. Write $v=a\rho$ near the boundary. By Stokes
and $d_i W=0$,
\begin{equation}\label{eq:qdir-stokes}
 \int_U Hv\wedge W\wedge M
 =\int_U v W\wedge d_0d_1M
 +\int_U\delta(\rho)\,a\,NN^*\wedge W\wedge M .
\end{equation}
In fact the Hessian of $v$ extended by zero is
$\mathbf 1_U Hv-\delta(\rho)aNN^*$, which fixes the sign.
On $\partial U$ we have
$Hv=aH\rho+N V(da)^*+V(da)N^*$. Wedging with $NN^*$ kills
the last two terms, as is seen in a frame starting with $N/|N|$.
Since $X^n=(\det X)dV$ and
$nX^{n-1}\wedge Y=(Y:\operatorname{cof}X)dV$, taking $W=(Hv)^{n-1}$
and $M=\theta$ gives
\begin{equation}\label{eq:qdir-mixed}
 n\int_U\theta\det Hv\,dV
 =\int_U v H_0\theta:\operatorname{cof}(Hv)\,dV+
 \int_U\delta(\rho)\theta\,a^n J_\rho\,dV .
\end{equation}
Ordinary integration by parts on $A:Hv$ now yields
\begin{align}
 \int_U\theta\mathcal E(v)\,dV
 +\frac1n\int_U v H_0\theta:\operatorname{cof}(Hv)\,dV
 &=\int_U v H^*(\theta A)\,dV \nonumber\\
 &\quad+\int_U\delta(\rho)\theta
       \left(aN^*AN-\frac{a^n}{n}J_\rho\right)dV .
 \label{eq:qdir-local}
\end{align}
For $\theta\ge0$ and $a\ge0$, maximizing in $a$ bounds the last
integral by $\mathcal B(\theta,A)$. This proves the desired local
inequality for smooth solutions with nonnegative boundary slope.

\subsection{Comparison and the global solution}

Let $F=\sigma_k^{1/k}$ and define
\[
 \mathcal K=\overline{\left\{
   \frac{(DF(G),1)}{\operatorname{tr}DF(G)}:\ G\in\Gamma_k
 \right\}}.
\]
Concavity and homogeneity give $\operatorname{tr}DF(G)\ge F(I)>0$.
Thus $\mathcal K$ is compact, with $Q\ge0$ and
$\operatorname{tr}Q=1$ for $(Q,t)\in\mathcal K$. We take the
viscosity formulation of \eqref{eq:qdir-equation} to be
\begin{equation}\label{eq:qdir-bellman}
 \inf_{(Q,t)\in\mathcal K}\{Q:\widehat H u-t f^{1/k}\}=0,
\end{equation}
with nonnegativity at upper tests and nonpositivity at lower tests.
At a matrix $X$ the infimum is nonnegative precisely if
$X\in\Gamma_k$ and $F(X)\ge f^{1/k}$. Inside the cone this is the
supporting-plane description of $F$. Outside, take $a\ge0$ with
$X+aI\in\partial\Gamma_k$ and use $G=X+(a+\delta)I$.
Then $DF(G):X\le F(G)\to0$ as $\delta\downarrow0$.
At equality the tangent at $X$ gives zero, and strict inequality
gives a positive infimum by applying the characterization to
$X-\delta I$ for small $\delta>0$.

Substitute $u=ew$ and reverse the sign in \eqref{eq:qdir-bellman}.
This gives the supremum over $\mathcal K$ of
\[
 -\operatorname{tr}(\Sigma_Q^{\mathsf T}\Sigma_Q D^2w)
  +b_Q\cdot Dw+c_Qw+t f^{1/k},
 \qquad c_Q=-Q:\widehat H e\ge c_*>0 ,
\]
where $\Sigma_Q$ is the real matrix of
$\sqrt e\,Q^{1/2}\Omega^{-1/2}V$. The coefficients
$\Sigma_Q,b_Q,c_Q$ are uniformly Lipschitz in $x$ by the product
rule. For the penalty $\alpha|x-y|^2/2$, testing the upper block
matrix bound of \cite[Theorem~3.3]{CIL} on corresponding pairs
of rows bounds the second-order difference by
$3\alpha\|\Sigma_Q(x)-\Sigma_Q(y)\|_{\rm HS}^2
\le C\alpha|x-y|^2$. The other terms cost
$C(|x-y|+\alpha|x-y|^2)$ on bounded ranges of $w$. To obtain the
same condition for all $w$, truncate $w$ outside the range in
question in the term $(c_Q-c_*)w$ alone. This preserves strict
properness. Comparison follows from the cited theorem. For $C$ large
and $c>0$ small, $C\rho$ and $c\rho$ are lower and upper barriers
since $H\rho>0$. Perron's theorem \cite[Theorem~4.1]{CIL} gives the
solution between them.

\subsection{Smooth solutions on small domains}

We need exact smooth approximations up to the true boundary, with
no uniform derivative bounds on the approximants. Small domains
allow us to control the derivatives of the principal symbol in a
direct maximum principle argument.

\begin{lemma}\label{lem:qdir-local}
For every sufficiently small smooth domain $D\subset U$ with
defining function $r$ satisfying $Hr>0$ on $\overline D$,
the equation in \eqref{eq:qdir-equation} on $D$ with arbitrary
smooth boundary values has a smooth admissible solution up to
$\partial D$. The size restriction is independent of the
boundary data.
\end{lemma}

\begin{proof}
In this proof only, use $H$ for the conjugated operator $\widehat H$,
and transform $\Pi,V,P,S$ accordingly. Scale a small coordinate
ball to the unit ball and multiply the operator by the square of
the original radius, rescaling $f$ by homogeneity. We have
\[
 K^{-1}|\xi|\le|V(\xi)|\le K|\xi|,\qquad
 \Pi(I)\ge K^{-1}I,\qquad
 \|DV\|_{C^1}+\|P\|_{C^1}+\|S\|_\infty\le\delta^2 ,
\]
where $K$ is fixed and $\delta>0$ can be made as small as needed
depending only on $n,K$. Put $H'=H-S$ and $b=\delta|x|^2$. Thus
\begin{equation}\label{eq:qdir-weight}
 H'b\ge(\delta/K)I,\qquad
 e^bH(e^{-b})=-H'b+\Pi(Db\otimes Db)+S<0 .
\end{equation}

Subtracting a smooth extension of the boundary values introduces
a smooth matrix $B$ of arbitrary sign. Use the path
\[
 G=B+Hu\in\Gamma_k,\quad \sigma_k(G)=f_s,\quad u|_{\partial D}=0,
 \quad f_s=(1-s)\sigma_k(B+C_2Hr)+sf .
\]
Choose $C_2$ large with $B+C_2Hr>0$, so $f_s$ has a fixed positive
lower bound and $u=C_2r$ starts the path. We derive estimates on
smooth solutions uniform in $s\in[0,1]$. Admissibility extends to
the boundary since $f_s>0$ there. Write
\[
 M=D\log\sigma_k(G),\qquad Lw=M:Hw,\qquad L_0w=M:H'w,\qquad
 m=\operatorname{tr}M .
\]
Then $M>0$, $M:G=k$ and $m\ge k F(I)/\sup_{s,x} f_s^{1/k}>0$.
By \eqref{eq:qdir-weight}, division by $e^{-b}$ gives the maximum
principle for $L$ and comparison for the nonlinear equation.
The barriers $Cr$ and $-Cr$ give $Cr\le u\le -Cr$ for large $C$.
Indeed $B-CHr<0$ cannot dominate an admissible matrix at a positive
maximum of $e^b(u+Cr)$. This also bounds $Du$ on $\partial D$.

At the evaluation point diagonalize $M$ by a constant unitary
change of frame and denote the eigenvalues by $\mu_i$. Write $Y_{ia}$
for the four real vector fields given by row $i$ of the rotated
$V$, and abbreviate $\sum' g(Y)=\sum_{i,a}\mu_i g(Y_{ia})$.
The principal part of $Lw$ is $\sum' D^2w(Y,Y)$.
Below $C_K$ depends only on $n,K$ and $C$ may depend on all fixed
data. Both can increase from line to line.

\smallskip\noindent\textit{First derivatives.} For $J=|Du|^2$ we claim
\[
 L_0J\ge\sum'|D^2u\,Y|^2-C_K\delta^2 Jm-Cm .
\]
Indeed differentiating $\log\sigma_k(G)=\log f_s$ gives
\[
 L_0 u_j=(\log f_s)_j-
 M:(B_j+P_j(Du)+S_j u+Su_j)-2\sum' D^2u(Y,\partial_jY).
\]
Multiply by $2u_j$ and sum. The last term is absorbed by one
of the two copies of $\sum'|D^2u\,Y|^2$ in the product rule, at cost
$C_K\delta^4 Jm$. The remaining errors are bounded by
$C_K\delta^2 Jm+C(1+\sqrt J)m$, giving the claim by Young's
inequality. At a positive interior maximum of $e^bJ$,
\[
 0\ge e^{-b}L_0(e^bJ)=L_0J+J\big(L_0b-\textstyle\sum'(Yb)^2\big).
\]
Since $L_0b\ge(\delta/K)m$ and $\sum'(Yb)^2\le C_K\delta^2m$,
this bounds the gradient.

\smallskip\noindent\textit{Boundary second derivatives.} On a collar let $T_j$, $1\le j\le3n$, be the orthogonal projections
of the coordinate fields onto the levels of $r$ and let
$T_0=Dr/|Dr|^2$. For $T$ any of these fields we have
\begin{equation}\label{eq:qdir-bracket}
 |L(Tu)|\le Cm+C\sum'\sum_{j\ge1}|Y(T_j u)|.
\end{equation}
To see this, first change the quaternionic frame smoothly on each
member of a finite collar cover so that $V(Dr)=|V(Dr)|e_1$,
conjugating the whole equation. Then diagonalize $M$ by a constant
rotation as before. Each $Yr$ is now a constant multiple of
$|V(Dr)|$. Since $Tr$ is constant,
\[
 [T,Y]=T(\log |V(Dr)|)Y+Z,\qquad Zr=0 .
\]
When differentiating the equation along $T$, the second-order
commutator is
\[
 D^2(Tu)(Y,Y)-T\big(D^2u(Y,Y)\big)
 =-2D^2u(Y,[T,Y])+Du\big(D^2T(Y,Y)\big).
\]
The coefficient of $Y$ in the bracket is common to all rows, so
that contribution is $O(m)$ by
$\sum' D^2u(Y,Y)=k-M:(B+P(Du)+Su)$. Write $Z=\sum_{j\ge1}Z^jT_j$
with bounded coefficients. The gradient estimate then gives
\eqref{eq:qdir-bracket}, since all lower-order commutators are bounded
by $Cm$.

Put $J_T=\sum_{j\ge1}(T_j u)^2$. The identity
$L(w^2)=2wLw+2\sum'(Yw)^2-(M:S)w^2$ and
\eqref{eq:qdir-bracket} give $L(J_T\pm Tu)\ge-Cm$ by absorption
of the terms linear in $Y(T_j u)$. Since $Lr\ge c m$,
$J_T\pm T_j u+C_1r$ has nonnegative $L$ for $C_1$ large.
For $j\ge1$ it vanishes on $\partial D$ and is nonpositive on the
inner collar boundary after increasing $C_1$. Thus
$|T_j u|\le C_1|r|$. This bounds the mixed derivatives, and
$u=0$ gives the tangential ones.

Only the entry of $G$ along $V(Dr)$ contains the double normal
derivative, with coefficient $|V(Dr)|^2/|Dr|^2$. Write $G_T$
for the compression to $V(Dr)^\perp$. The case $k=1$ follows
directly by taking the trace. For $k\ge2$ put
\[
 m_0=\min_{\partial D,\,E} E:G_T ,
\]
where $E$ ranges over trace-one elements of the closed dual cone
of $\Gamma_{k-1}$ in that complement. These form a compact set of
positive semidefinite matrices. By the compression property $m_0>0$
for each solution. At a minimizing point $p$ extend the minimizer
$E$ by a smooth local unitary frame of the complement. On $\partial D$,
$G_T=B_T+(T_0u)(Hr)_T$, whence
\[
 T_0u\ge \zeta:=\frac{m_0-E:B_T}{E:(Hr)_T},\qquad T_0u(p)=\zeta(p).
\]
The formula defines $\zeta$ on a fixed neighborhood with bounded
$C^2$ norm since $Hr>0$ and $m_0$ is bounded above. In a small ball
about $p$ intersected with $D$, use the barrier
\[
 w=T_0u-\zeta-J_T+C_3|x-p|^2-C_4r .
\]
Choose $C_3$ large for $w\ge0$ on the spherical face, then $C_4$
large for $Lw\le0$ by the estimate for $J_T-T_0u$. On the true face
$w\ge0$ with equality at $p$. Hence $w\ge0$ inside, and
$T_0w(p)\le0$ bounds $T_0(T_0u)(p)$ above. The lower bound follows
from $\operatorname{tr}G>0$.

Thus $G(p)$ is bounded and $\sigma_k(G(p))$ is bounded below by
a positive constant. It stays in a compact subset of $\Gamma_k$,
so its compressions stay in a compact subset of $\Gamma_{k-1}$.
This proves a uniform lower bound for $m_0$. At every boundary
point duality gives $G_T-(m_0/2)I\in\Gamma_{k-1}$.
Consequently the coefficient $\sigma_{k-1}(G_T)$ of the normal
entry in $\sigma_k(G)$ is bounded below by a positive constant.
All other entries are bounded, giving the full boundary estimate.

\smallskip\noindent\textit{Interior second derivatives.} Return to the original frame, with only the constant rotation
at the evaluation point. Let $\lambda$ be the largest eigenvalue
of $D^2u$. Since $\operatorname{tr}G>0$ bounds the trace of $D^2u$
against $V^{\mathsf T}V$ from below (viewing $V$ as a real map),
$|D^2u|\le C+C_K\max(\lambda,0)$. At a positive interior maximum of
$e^b\lambda$, choose a constant orthonormal eigenbasis
$v=v_1,v_2,\ldots,v_{3n}$ with eigenvalues $\lambda=\lambda_1\ge
\cdots\ge\lambda_{3n}$. The largest eigenvalue $\widetilde\lambda$
of $D^2u-I+v\otimes v$ touches $\lambda$ from below and is smooth
near the point. Eigenvalue differentiation gives
\[
 Du_{vv}=-\lambda Db,\qquad
 L_0\widetilde\lambda=L_0u_{vv}
    +2\sum'\sum_{j>1}\frac{|D^3u(Y,v,v_j)|^2}{\lambda-\lambda_j+1}.
\]
Concavity gives $M:G_{vv}\ge(\log f_s)_{vv}$. Expanding,
\[
 L_0u_{vv}\ge -Cm-C_K\delta^2\lambda m
             -4\sum' D^3u(v,Y,D_vY).
\]
Here the coefficients multiplying $D^2u$ are bounded by a constant
times $|D^2V|+|DV|^2+|DP|+|S|$. The component of $D_vY$ parallel
to $v$ costs $C_K\delta^3\lambda m$ by the first derivative
condition. Absorb the orthogonal terms into the positive second
variation using $4|AB|\le2A^2/t+2tB^2$ with
$t=\lambda-\lambda_j+1\le C+C_K\lambda$ and
$B=\langle D_vY,v_j\rangle$. The cost is at most
$Cm+C_K\delta^4\lambda m$. As for the gradient, we conclude that
\[
 0\ge e^{-b}L_0(e^b\widetilde\lambda)
     \ge(\delta/K-C_K\delta^2)\lambda m-Cm .
\]
This proves the $C^2$ estimate.

\smallskip\noindent\textit{Continuation.} The bounded matrices $G$ stay in a compact subset of $\Gamma_k$
since $\inf f_s>0$. We describe the reduction to uniformly elliptic
estimates, in particular the normalization needed at the boundary.
Write $D_0=B+P(Du)+Su$, uniformly Lipschitz, and choose $b_0$ so
large that $C(x)=D_0(x)+b_0\Pi_x(I)$ is uniformly positive definite.
Let $J$ be the infimum of the affine tangents to $\log\sigma_k$
on a fixed compact subset of $\Gamma_k$ containing neighborhoods of
both ranges $G$ and $C(x)$. Then $J$ is concave, uniformly elliptic
and Lipschitz on all matrices and agrees with $\log\sigma_k$ on
this set. For $z=u-b_0|x|^2/2$ the equation becomes
\[
 \Phi(D^2z,x)=g(x),\qquad
 \Phi(X,x)=J(C(x)+\Pi_x(X))-J(C(x)),\qquad
 g=\log f_s-J(C(x)).
\]
The operator is concave and uniformly elliptic on real Hessians by
the two-sided bounds on $V$. We have $\Phi(0,x)=0$,
$g$ uniformly Lipschitz and
$|\Phi(X,x)-\Phi(X,y)|\le C'|X|\,|x-y|$. For $|X|$ bounded below
use Lipschitz continuity of $J$. For small $|X|$, integrate $DJ$
on the segment from $C(x)$ to $C(x)+\Pi_x(X)$ where $J$ is smooth.

By \cite[Theorem~1.2]{SS}, $z$ has uniformly bounded quadratic
boundary expansions $P_p$ at $p\in\partial D$, with errors
$O(|x-p|^{2+\beta})$, $\beta$-H\"older Hessians $Z_p=D^2P_p$ and
$\Phi(Z_p,p)=g(p)$ for some $\beta>0$. For $y$ at small distance
$2h$ from a nearest boundary point $p$, apply
\cite[Theorem~3.4]{TWWY} to the bounded function
$h^{-2-\beta}(z-P_p)(y+h t)$ on the unit ball. Its operator is
\[
 h^{-\beta}\big[\Phi(Z_p+h^\beta X,y+h t)-\Phi(Z_p,y+h t)\big].
\]
It has fixed ellipticity and spatial Lipschitz bound $C(1+|X|)$.
The rescaled right side $h^{-\beta}(g-\Phi(Z_p,\cdot))(y+h t)$
has bounded Lipschitz norm. In odd dimensions extend independently
of one more variable and add that second derivative to the operator.
The estimate gives $|D^2z(y)-Z_p|\le C h^\beta$ and a uniform
$C^\alpha$ bound for $D^2z$ on $B_{h/2}(y)$ for some
$0<\alpha\le\beta$. For pairs farther apart both boundary distances
are at most five times the separation, so compare with the nearest
boundary expansions. Together with the interior estimate away from
the boundary this gives a uniform $C^{2,\alpha}(\overline D)$ bound.

For $0<\alpha'<\alpha$, the linearization on $C^{2,\alpha'}$
functions vanishing at the boundary is an isomorphism onto
$C^{\alpha'}$ by Schauder theory and \eqref{eq:qdir-weight}.
Such solutions bootstrap to smoothness by interior and tangential
boundary difference quotients. Indeed, in flattened coordinates
the latter have zero flat boundary data and satisfy linear equations
with uniformly $C^{\alpha'}$ coefficients and right sides obtained
by integrating the derivative along nearby admissible jets.
Strict ellipticity solves for the second normal derivative, supplying
the remaining pure normal derivatives at each step. Openness now
follows by the implicit function theorem and closedness by compactness
in $C^{2,\alpha'}$ and separation from $\partial\Gamma_k$.
\end{proof}

\subsection{Passage to the cofactor measure}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:qdir}]
We return to the original operator $H$.

\smallskip\noindent\textit{Approximation up to the boundary.} There is a finite cover of $\overline U$ by patches on each of
which the solution $u$ is a uniform limit of smooth admissible
solutions $v$ of the same equation, with $C\rho\le v\le c\rho$.
For interior patches use small balls, whose defining functions
$|x-p|^2-a^2$ have positive $H$ by $\Pi_p(I)>0$.
At $p\in\partial U$ use the domain with defining function
$r=\rho+L\chi(|x-p|^2)$, where $\chi$ is smooth, convex, zero up to
$a^2$ and strictly increasing thereafter. Choose $a$ small, then $L$
large so the patch lies inside $B_{2a}(p)$. For $s=|x-p|^2$,
\[
 H(\chi(s))=\chi'(s)(H-S)s+\chi''(s)\Pi(ds\otimes ds)+S\chi(s)
 \ge0
\]
since $(H-S)s$ is uniformly positive and $0\le\chi(s)\le s\chi'(s)$.
The zero level is regular. At a critical zero $D\rho$ would be
antiparallel to $x-p$ and $\sqrt s\ge a$, so Taylor expansion
at $x$ would give
\[
 \sqrt s+O(a^2)=-\rho(x)/|D\rho(x)|
       =\chi(s)/(2\sqrt s\,\chi'(s))\le\sqrt s/2 .
\]
This is impossible for small $a$.

On each patch boundary approximate $u$ by smooth data $\rho a_i$
with $c\le a_i\le C$, approximating $u/\rho$ away from $\rho=0$
and blending to a constant in $[c,C]$ near $\rho=0$.
Lemma~\ref{lem:qdir-local} and comparison give solutions $v_i$
between the same barriers. They converge uniformly since
$u\pm\epsilon e$ are upper and lower barriers when
$\epsilon=\|(v_i-u)/e\|_{L^\infty(\partial D)}$, by $He<0$.
In particular the boundary slopes $a=v_i/\rho$ on the true boundary
stay in $[c,C]$. All cutoffs below avoid the artificial faces.

\smallskip\noindent\textit{Control of lower powers.} We record two algebraic bounds for $X=\widehat H v$.
For $0\le j\le n-2$ the sum of the absolute $j$-fold eigenvalue
products is at most $3\sigma_j(X)$. Also, in trace norm,
\begin{equation}\label{eq:qdir-cof}
 \|\operatorname{cof}X\|_1
 \le f+2\sqrt{2\,\sigma_{n-2}(X)\mathcal E(v)/\det\Omega}.
\end{equation}
Both are immediate for $X\ge0$. Otherwise write $b=-\lambda_1$,
$P=\prod_{i>1}\lambda_i$ and $S'=\sum_{i>1}\lambda_i^{-1}$.
Then $f=P(1-bS')>0$. Counting cancellations in
$S'\sigma_j(\lambda')$ gives
\[
 b\sigma_{j-1}(\lambda')
 \le\frac{bS'}{n-j}\sigma_j(\lambda')
 \le\tfrac12\sigma_j(\lambda')\qquad (1\le j\le n-2),
\]
proving the first assertion throughout $\Gamma_{n-1}$.
In particular $\sigma_{n-2}(X)\ge PS'/2$. Since
$\|\operatorname{cof}X\|_1=f+2bPS'$ and
$\mathcal E(v)/\det\Omega\ge b^2PS'$ by \eqref{eq:qdir-gap},
we obtain \eqref{eq:qdir-cof}.

For $j\le n-2$, diagonalization and congruence by $\Omega^{1/2}$
therefore give
\[
 |(Hv)^j|\,dV\le C\sigma_j(X)\,dV
 \le C'(Hv)^j\wedge\Omega^{n-j}.
\]
Indeed the mixed density on the right has coefficient
$\det\Omega\,\sigma_j(X)/\binom n j$. Its integral is uniformly
bounded on smaller patches, including the true boundary.
To prove this, induct from $j=0$ using \eqref{eq:qdir-stokes} with
$W=(Hv)^{j-1}$ and $M=\theta\Omega^{n-j}$, where $\theta$ is a
nonnegative cutoff of weight $(n-j)/n$ equal to one on the smaller
patch. The interior term is bounded by the induction hypothesis
on a slightly larger patch and the uniform bound on $v$.
On the boundary $NN^*$ replaces each remaining $Hv$ by $aH\rho$
in the wedge product, and $a$ is bounded. No closedness of $\Omega$
is needed. The proof applies to sums of a fixed number of approximants
by convexity of $\Gamma_{n-1}$. Polarizing the powers gives the same
variation bounds for mixed products of up to $n-2$ Hessians.

\smallskip\noindent\textit{The cofactor bound.} In \eqref{eq:qdir-local} take $\theta=\zeta^4$ with $\zeta$ a
smooth cutoff equal to one on a smaller patch. Then
$|H_0\theta|\le C\sqrt{\theta}$ and the right side is bounded above.
Using
$\operatorname{cof}(Hv)=(\det\Omega)\Omega^{-1/2}
(\operatorname{cof}X)\Omega^{-1/2}$,
\eqref{eq:qdir-cof} and Cauchy--Schwarz, we get
\[
 \int_U\theta\mathcal E(v)\,dV
 \le C+C\left(\int_U\theta\mathcal E(v)\,dV\right)^{1/2}
         \left(\int_{\supp\zeta}\sigma_{n-2}(X)\,dV\right)^{1/2}.
\]
The last factor is bounded by the preceding argument. Thus
$\mathcal E(v)$ has bounded integral on the smaller patch and
\eqref{eq:qdir-cof} gives a uniform variation bound there for
$\operatorname{cof}(Hv)dV$ up to the true boundary.

\smallskip\noindent\textit{The limit.} For two approximants $v,w$ on a common patch,
\[
 (Hv)^{n-1}-(Hw)^{n-1}
 =H(v-w)\wedge\sum_{j=0}^{n-2}(Hv)^j\wedge(Hw)^{n-2-j}.
\]
Against any smooth two-form of weight $1/n$ compactly supported
in the interior, \eqref{eq:qdir-stokes} moves the derivatives onto
the test form. The mixed bounds give an error
$O(\|v-w\|_\infty)$. Thus $n(Hv)^{n-1}$ converges distributionally
in $U$, independently of the patch and sequence. Its limit is
$d_0$- and $d_1$-closed, and by the cofactor pairing it defines
a finite matrix measure $R$ on $U$ with $\Omega:dR=\mu\,dV$.
Finiteness follows from the variation bounds and the finite cover.
Moreover $v\operatorname{cof}(Hv)dV$ converges to $u\,dR$
against continuous tests reaching the true boundary. Indeed the
integral of $|v|$ against the cofactor variation on $|\rho|<\tau$
is uniformly $O(\tau)$ by the barriers. In the interior use uniform
convergence and the variation bound.

Finally take a smooth nonnegative partition of unity on $\overline U$
subordinate to the smaller patches. In \eqref{eq:qdir-local} take
$\theta$ equal to $\eta$ times each partition function, discard
$\theta\mathcal E(v)\ge0$ and bound the boundary term by
$\mathcal B(\theta,A)$. Pass to the limit and sum. All derivatives
of the partition cancel by linearity, proving \eqref{eq:qdir-ineq}.
\end{proof}

\section{The wave current}\label{sec:qwave}

We construct a positive semidefinite matrix $\mathcal A$ for which
$H^*(\psi\mathcal A)$ is close to $\mathcal A:H_0\psi$.
The construction uses a Euclidean Gaussian throughout. Curvature
enters the oscillatory factor through the full phase difference.

Work in the normalization of Section~\ref{sec:realize} with
$\nu_0=h^a$, $0<a<1/20$. Thus $A,B-I,J=O(h^a)$ with their
required derivatives. For $r_-=h^{1-a}$, $R=1/r_-$ and
$\ell=1+|\log h|$, put
\[
 r=|\tau|,\qquad \delta=(h/r)^{1/2},\qquad W=r\delta,
 \qquad \delta_-=(h/r_-)^{1/2},\qquad \delta_R=(h/R)^{1/2}.
\]
On $r_-/2\le r\le R$ we have
$\delta+W\lesssim h^{a/2}$ and $\delta W=h$.
We take $|T|\lesssim 1+r$ and use input $f$ supported on a fixed
patch with $\|f\|_{2q}\lesssim1$. Write $F=|f|^2$.
The power $N$ in the errors below can be prescribed in advance.
We will use three estimates from this section. The adjoint bound
\eqref{eq:waveadj} controls the error in \eqref{eq:qdir-energy}.
At $r\asymp r_-$, \eqref{eq:waveenergy} recovers the desired
oscillatory integral from the left side of that inequality. At
$r\asymp R$, \eqref{eq:waveboundary} bounds its boundary term by
the input norm.

\subsection{The kernel and its moments}

Put $D=p-y$. Follow the original smooth commuting fields from
$(y,b,T)$ along $y+sD$, $0\le s\le1$, and set
\[
 S(y,b,T,p)=\int_0^1 b(s)\cdot D\dd s .
\]
Along a leaf $b\cdot dy$ is closed by symmetry of $M=A+TB$.
Thus $S_p=b(1)$, and on the physical chart
$S=\phi(z,p)-\phi(z,y)$. The flow stays in the extended chart for
$|D|\le 2\ell\delta$ since $(1+r)\ell\delta=o(1)$.
Take $\vartheta$ smooth, equal to one on the unit ball and
supported in the ball of radius two. Set
\[
 g_\xi(p)=(h^2r)^{-d/2}\vartheta(D/(\ell\delta))f(p)
  \exp\!\left(\frac{iS}{h}+i\xi\cdot p-
        \frac{|D|^2+|\eta|^2}{2\delta^2}\right).
\]
We identify the auxiliary complex coordinates with $\mathbb C_{\mathbf k}$
and write $I_e(s+it)=s+e\mathbf i t$, $e=\tau/r$.
This is a real algebra embedding of $\mathbb C$ into the quaternions.
Define
\begin{equation}\label{eq:wavegram}
 \begin{aligned}
 U_\xi&=\int\binom{1}{-(D+\mathbf k\eta)/2} I_e(g_\xi(p))\dd p,
 \qquad
 \mathcal A=\int U_\xi U_\xi^*\dd\nu(\xi),\\
 \mu_0&=\mathcal A_{00}=\int\left|\int g_\xi(p)\dd p\right|^2\dd\nu(\xi),
 \end{aligned}
\end{equation}
where
\[
 d\nu(\xi)=\langle\xi\rangle^{-d}
 \langle\delta_R\xi\rangle^{-m_\nu}\dd\xi,
 \qquad \langle\xi\rangle=(1+|\xi|^2)^{1/2}.
\]
Choose $m_\nu$ sufficiently large depending on $a,N,d$.
The measure has mass $O(\ell)$ and is independent of the evaluation
point. In particular $\mathcal A$ is smooth and positive semidefinite.
Terms differentiated on $\vartheta$, and the whole current where
$|\eta|\ge\ell\delta$, are $O(h^N)$ with any fixed number of
derivatives, by Gaussian decay and $\|f\|_1\lesssim1$. Indeed the
flow and its fixed derivatives cost at most powers of $h^{-1}$
by rescaling the label segment by $1+r$.

The averaging in $\xi$ controls moments by the time entry.
For a multiplier $m$ supported in $|u|\le3\ell$ with
$\|m\|_{C^k}\lesssim\ell^{C_k}$ for sufficiently many $k$,
independent of $\xi$, we have
\begin{equation}\label{eq:wavemoment}
 \int\left|\int m(D/\delta)g_\xi(p)\dd p\right|^2\dd\nu(\xi)
 \lesssim\ell^C\mu_0.
\end{equation}
Indeed Fourier inversion gives a convolution in $\xi$ with kernel
dominated by $C_L\ell^{C_L}K_\delta$,
$K_\delta(\xi)=\delta^d\langle\delta\xi\rangle^{-L}$. For
$L>d+m_\nu$ we have $K_\delta*\nu\lesssim\ell\,d\nu/d\xi$.
In the integral over $|\xi-\zeta|\le|\xi|/2$ the density at
$\zeta$ is comparable to that at $\xi$. The remainder is bounded
by $C\ell K_\delta(\xi)$, which suffices since
$\delta_R\le\delta\lesssim1$. Cauchy--Schwarz now gives
\eqref{eq:wavemoment}. The estimate is homogeneous in the multiplier
bounds and applies to paired integrals by Cauchy--Schwarz.
In particular, inserting cutoffs equal to one on the support of
$\vartheta$, for $|\eta|\le\ell\delta$ we have
\begin{equation}\label{eq:waveblocks}
 |\mathcal A_{0j}|\lesssim\ell^C\delta\mu_0,\qquad
 |\mathcal A_{ij}|\lesssim\ell^C\delta^2\mu_0
 \quad (i,j>0).
\end{equation}

\subsection{Cancellation in the flat model}

Take $M=T I$, $J=0$. In the flat coframe
\begin{equation}\label{eq:waveframe}
 (dT,d\tau),\qquad (dX+y\,dT,dP+y\,d\tau),
 \qquad X=b-Ty,\qquad P=-\tau(y+\mathbf k\eta),
\end{equation}
the current is given by \eqref{eq:wavegram}. When passing to
Cartesian triples we subtract $y$ times the time row from the
spatial rows of the column. Thus the Cartesian column and phase are
\[
 C_p=\binom{1}{-(p+D_0)/2},\qquad D_0=-P/\tau=y+\mathbf k\eta,
 \qquad X\cdot p+T|p|^2/2.
\]
We have discarded a common scalar phase, which cancels in the Gram
matrix. In this calculation omit $\vartheta$ and allow any fixed
compactly supported input.

For $e_\alpha=1,\mathbf i,\mathbf j$ respectively, $\alpha=0,1,2$,
the real matrix of a hyperhermitian $G$ is
$G^\R_{j\beta,m\alpha}=\operatorname{Re}(\overline e_\beta
G_{jm}e_\alpha)$. In Cartesian coordinates $x_{m\alpha}$,
$G:H_{\rm fl}u=G^\R:D^2u$ by the symbol formula. We show that
$\mathcal A^\R$ is divergence free. It suffices to show that
\[
 \mathcal D(G)_j=\sum_{m,\alpha}
 (\partial_{x_{m\alpha}}G_{jm})e_\alpha
\]
vanishes for the sum of $C_p K C_l^*$ and its term with $p,l$
interchanged, where $K=I_e(g_\xi(p)\overline{g_\xi(l)})$.

By joint rotation of $\tau,P$ we can take $\tau=r>0$. Indeed
$D_0$ is unchanged and rotation by $\theta$ conjugates $e\mathbf i$
by $\exp(\mathbf k\theta/2)$, giving exactly the rotation of
the auxiliary slots. Write $\tau=u+\mathbf k v$, $P=U+\mathbf k V$
and $K=k_0+\mathbf i k_1$ at this point. Direct differentiation gives
\begin{align*}
 K_T&=K\mathbf i(|p|^2-|l|^2)/(2h),&
 K_X&=K\mathbf i(p-l)/h,\\
 K_U&=-K(p+l-2y)/h,& K_V&=2K\eta/h,\\
 K_u&=-K\left(\frac dr+
 \frac{|p|^2+|l|^2-2|y|^2-2|\eta|^2}{2h}\right),&
 K_v&=K\eta\cdot(p+l)/h+\mathbf j k_1/r.
\end{align*}
In $\mathcal D(K C_l^*)$ the derivatives of $C_l^*$ contribute
$dK\mathbf i/r$, cancelling the first term of $K_u\mathbf i$.
The coefficient multiplying $K/(2h)$ is
\begin{align*}
 &\mathbf i\big[-2|l|^2+2|y|^2+2(l-y)\cdot(l+y)\big]\\
 &\quad+\mathbf j\,\eta\cdot
 [2(p+l)-(p-l)-(p+l-2y)-2(l+y)]=0 .
\end{align*}
Only $-k_1/r$ remains. Since $(D_0)_u=-D_0/r$,
$(D_0)_v=-\mathbf kD_0/r$, the product rule therefore gives
\[
 \mathcal D(C_p K C_l^*)=-C_pk_1/r+
 \frac1{2r}\binom{0}{D_0(K-\overline K)+(K-\overline K)\overline{C_{l,\mathrm{sp}}}}
 \mathbf i .
\]
On interchanging $p,l$, $K$ becomes $\overline K$. The sum is zero
since $K-\overline K=2\mathbf i k_1$ and $C_l-C_p$ is real.
Thus the Cartesian product rule yields
\begin{equation}\label{eq:flatwaveadj}
 H_{\rm fl}^*(\chi\mathcal A)=\mathcal A:H_{\rm fl}\chi .
\end{equation}
This scalar identity persists in any coordinates with the pulled
back volume and dual changes of frame.

\subsection{The adjoint error}

At a center $(y_c,b_c,T_c,\tau_c,\eta_c)$ with
$|\eta_c|\le\ell\delta_c$, take \eqref{eq:zoom} with $l=\delta_c$,
using the smooth leaf $(b_0,T_0)$ through the center. Thus
\begin{equation}\label{eq:wavecoords}
 x=\frac{b-b_0(y)}{W_c},\qquad t=\frac{T-T_0(y)}{r_c},\qquad
 s=\frac{\tau}{r_c},\qquad v=\frac{y-y_c}{\delta_c},\qquad
 w=\frac{\eta}{\delta_c}.
\end{equation}
Use a subscript $c$ for central scales, and $D_{\rm sc}$ for
differentiation in these coordinates. Write
$E=\operatorname{diag}(r_c,W_c I_d)$ and
$H^{\rm sc}=E H E$, $H_0^{\rm sc}=E H_0 E$.
The flat operator $H_c$ here is the Cartesian Hessian expressed in
\begin{equation}\label{eq:waveflatframe}
 (dt,ds),\quad (dX'+v\,dt,dP'+v\,ds),\qquad
 X'=x-tv,\qquad P'=-s(v+\mathbf k w).
\end{equation}
Its Cartesian density in \eqref{eq:wavecoords} is $|s|^{2d}$.
By the coframe estimates after \eqref{eq:zoom}, the coefficients
of order $j$ of $H^{\rm sc}-H_c$ and $H_0^{\rm sc}-H_c$ are
$O(h^a\ell^C)$ in $C^j$, $0\le j\le 2$. Up to a positive constant
the density of $dV$ differs from $|s|^{2d}$ by
$O_{C^2}(h^a\ell^C)$. These bounds on a fixed neighborhood use
sufficiently many matching jets of the smooth and analytic systems.
All the flat coefficients and their required derivatives cost at
most powers of $\ell$ by \eqref{eq:waveflatframe}.

\begin{lemma}\label{lem:waveadj}
For every smooth real $\chi$ one has at the center
\begin{equation}\label{eq:waveadj}
 |H^*(\chi\mathcal A)-\mathcal A:H_0\chi|
 \lesssim r_c^{-2}(h^a\ell^C\mu_0+h^N)
       (|\chi|+|D_{\rm sc}\chi|).
\end{equation}
\end{lemma}

\begin{proof}
Put $\mathcal A^{\rm sc}=r_c^2 E^{-1}\mathcal A E^{-1}$, so
the spatial column in \eqref{eq:wavegram} is divided by $\delta_c$.
Set $p=y_c+\delta_c u$ and choose $S_0$ with $dS_0=b_0\cdot dy$.
Subtract $S_0(p)-S_0(y)$ from $S$, absorbing $e^{i S_0(p)/h}$ into
the input. The factor depending on $y$ cancels in the Gram matrix.
As $W_c\delta_c=h$, the new phase in units of $h$ is the integral
of $x\cdot dv$ along the transformed fields. We claim it equals
\begin{equation}\label{eq:waveexp}
 x\cdot(u-v)+t|u-v|^2/2+\mathcal E,\qquad
 \|\mathcal E\|_{C^k}\lesssim_k h^a\ell^{C_k}
 \quad (|u|\le4\ell),
\end{equation}
including derivatives in $u$. In fact the transformed coefficients
are
\[
 \frac{M(y,b,T)-M(y,b_0,T_0)}{r_c}=tI+O_{C^k}(h^a\ell^{C_k}),
 \qquad \frac{\delta_c}{r_c}(J(y,b)-J(y,b_0))
     =O_{C^k}(h^a\ell^{C_k})
\]
on $|v|\lesssim\ell$, $|x|\lesssim \ell^2$, $|t|\lesssim1$.
The $b$ differences contain $W_c x$ and
$(1+r_c)W_c/r_c=\delta_c+W_c$. Differentiating the leaf uses
$\partial_v b_0=\delta_c M(y,b_0,T_0)$ and
$\partial_v T_0=\delta_c J(y,b_0)$. On the segment to $u$,
conjugate the equations by the shear
$(x,t)\mapsto(x+\lambda t(u-v),t)$, $0\le\lambda\le1$.
This shear and its inverse cost $O(1+\ell)$, so the remaining
vector field and its derivatives are $O(h^a\ell^{C_k})$.
The integral equation and its derivatives give the same bound
for the deviation from the flat flow, proving \eqref{eq:waveexp}.
Subtracting the entire leaf here avoids a potentially large
Taylor remainder in $S/h$.

In the flat comparison discard $\vartheta$ and use a fixed input
cutoff equal to one on $|u|\le3\ell$ and zero on $|u|\ge4\ell$.
The change near the center is confined to $|u-v|\gtrsim\ell$,
with error $O(h^N)$ through order two. Dropping $\mathcal E$ now
gives precisely the flat current $\mathcal A_c$ in
\eqref{eq:waveflatframe} at parameter one. Its Gaussian and spatial
column are
\[
 \exp\!\left(-|s|(|u-v|^2+|w|^2)/2\right),\qquad
 -(u-v+\mathbf k w)/2.
\]
The remaining constant factors and modulation can be included in
the input for each $\xi$. At the center $x=t=0$ the phase correction
vanishes identically in $u$ since both paths follow the central leaf.

It follows from \eqref{eq:wavemoment} and \eqref{eq:waveexp} that
for $j\le2$ at the center
\[
 |D_{\rm sc}^j\mathcal A^{\rm sc}|\lesssim\ell^C\mu_0+O(h^N),
 \qquad
 |D_{\rm sc}^j(\mathcal A^{\rm sc}-\mathcal A_c)|
 \lesssim h^a\ell^C\mu_0+O(h^N).
\]
Indeed each differentiated column is a sum of integrals with
multipliers as in \eqref{eq:wavemoment}, and in the difference
at least one factor contains a derivative of $\mathcal E$.
Derivatives on $I_e$ only differentiate coefficients of a real
linear map on $\mathbb C$, bounded since $|s|$ is near one.
All differentiations hold $u$ and the modulated input fixed.

For clarity, write the contractions of $\mathcal A^{\rm sc}$ with
$H^{\rm sc},H_0^{\rm sc}$ as $a^{ij}\partial_{ij}+b^i\partial_i+c$
and $a^{ij}\partial_{ij}+b_0^i\partial_i$ respectively, with
$a^{ij}=a^{ji}$. With $\omega$ the normalized density, the adjoint
difference in these coordinates equals
\begin{align*}
 &\left[2\omega^{-1}\partial_i(\omega a^{ij})-b^j-b_0^j\right]
   \partial_j\chi\\
 &\hspace{6mm}+
 \left[\omega^{-1}\partial_{ij}(\omega a^{ij})
 -\omega^{-1}\partial_i(\omega b^i)+c\right]\chi .
\end{align*}
The second derivatives of $\chi$ cancel exactly. Both brackets
vanish for the flat operator and current by \eqref{eq:flatwaveadj}.
The coefficient and current estimates bound each by
$O(h^a\ell^C\mu_0+h^N)$. The scaled difference is $r_c^2$ times
the original one, giving \eqref{eq:waveadj}.
\end{proof}

\subsection{Localization and the two ends}

We now relate the current to the observed density
\[
 D_{\rm obs}(z)=\left|h^{-d/2}\int
       e^{i\phi(z,p)/h}a_0(z,p)f(p)\dd p\right|^2
\]
for an amplitude with uniformly bounded input derivatives.
The input patch is a ball of radius $c\delta_-$ about $p_0$.
We assume $|\phi_y|\le c_0/4$ on the observation patch and twice
the input ball, with a fixed small $c_0>0$.

\smallskip\noindent\textit{Frequency localization.} For $f^\circ$ of $L^{2q}$ norm one supported on the input patch,
use in both $D_{\rm obs}$ and $\mathcal A$ the function
\[
 f=\zeta\widetilde f,\qquad
 \widehat{\widetilde f}(\theta)=\Gamma(h\theta)\widehat{f^\circ}(\theta).
\]
Here $\Gamma$ is smooth, supported in $B(0,c_0)$ and equal to one
on $B(0,c_0/2)$. Take $\zeta$ equal to one on the input ball,
supported in its double and with $j$-th derivatives
$O_j(\delta_-^{-j})$. Convolution gives $\|f\|_{2q}\lesssim1$.
The change in the normalized oscillatory integral is $O(h^N)$.
Indeed on the discarded frequencies
$|\phi_y+h\theta|\gtrsim 1+|h\theta|$. Integrating by parts $j>d/2$
times against the amplitude times $\zeta$ gives an $L^2_\theta$
bound $C_j h^{-d}(h/\delta_-)^j$ for the normalized kernel.
Apply Plancherel and $\|f^\circ\|_2\lesssim 1$.

With this input $\mathcal A=O(h^N)$ on $|b|\ge2c_0$.
The modes $|h\xi|\ge h^{a/4}$ have $\nu$-mass
$O(h^{am_\nu/4})$ since $\delta_R h^{-1+a/4}=h^{-a/4}$,
and the other factors cost only fixed powers of $h^{-1}$.
For the remaining modes insert the Fourier integral of
$\widetilde f$. On the support of $\vartheta$ we have
$S_p=b(1)=b+O(\ell(\delta+W))$, so
$|S_p+h\theta+h\xi|\ge c_0-o(1)$. In the variable $D/\delta$
the gradient of the phase has magnitude at least $c'/W$ and the
phase derivatives of order $j\ge2$ are bounded by
\[
 C_j\delta^j(1+r)^{j-1}/h=C_j W^{-1}(\delta+W)^{j-1}.
\]
This follows by differentiating the endpoint flow after scaling
the label segment by $1+r$. Each integration by parts gains
$O(W)$ up to logarithms, since $\delta\lesssim\delta_-$.
As $\|\widehat{\widetilde f}\|_1\lesssim h^{-d/2}\|f^\circ\|_2$,
this proves the claim. The current also vanishes for
$|y-p_0|\ge C\ell\delta_-$ by support.

\smallskip\noindent\textit{The lower end.} Take $r$ in a fixed annulus $r\asymp r_-$, and use
$b=\phi_y(z',y)$, $T=T(z',y)$. For $|z'-z|\lesssim W$ and
$|y-p_0|+|\eta|\lesssim\delta$ we have
\begin{equation}\label{eq:wavelower}
 \mu_0(z',y,\tau,\eta)\gtrsim W^{-2d}D_{\rm obs}(z).
\end{equation}
Indeed $\vartheta=1$ on the input. Up to a phase independent of $p$,
the ratio of the observed kernel to the scalar kernel defining
$g_0$ equals
\[
 W^d a_0(z,p)
 \exp\!\left(\frac{i(\phi(z,p)-\phi(z',p))}{h}
             +\frac{|p-y|^2+|\eta|^2}{2\delta^2}\right).
\]
After division by $W^d$ and a smooth cutoff to a fixed ball in
$(p-p_0)/\delta$ containing the input, all derivatives in this
variable are bounded. In fact
$\delta^j |z-z'|/h\lesssim1$ for $j\ge1$.
Fourier inversion therefore gives a superposition of
$e^{i\xi\cdot p}$ with density dominated by
$C_L\delta^d\langle\delta\xi\rangle^{-L}$. This has bounded mass
and is bounded by $C\,d\nu/d\xi$ for $L>d+m_\nu$.
Cauchy--Schwarz proves \eqref{eq:wavelower}.

Suppose that throughout a slight enlargement of the lower region
\begin{equation}\label{eq:waveloweromega}
 \lambda_-r^{-2} I\le\Omega\le\lambda_+r^{-2} I,\qquad
 0<\lambda_-\le\lambda_+ .
\end{equation}
Let $u\le0$ satisfy
$\Omega:\operatorname{cof}(Hu)\ge\mu=\mathcal A:\Omega$
in the admissible comparison sense.
At centers $(z,y_c,\tau_c,\eta_c)$ in the lower region consider
small fixed balls in
\begin{equation}\label{eq:wavemicro}
 \zeta'=\left(\frac{z'-z}{W_c},\,
 \frac{\tau-\tau_c}{W_c},\,
 \frac{y-y_c}{\delta_c},\,
 \frac{\eta-\eta_c}{\delta_c}\right).
\end{equation}
We require these balls to lie inside the enlargement and the domain.

In these coordinates $W_c^2 H$ has bounded coefficients and its
principal symbol sends the identity to a matrix comparable to $I$.
Indeed use \eqref{eq:zoom} with $l\asymp1$ small and shrink all
variables there by $\delta_c$. At fixed $y$ the smooth invertible
map $z'\mapsto (b-b_0(y),T-T_0(y))$ vanishes at $z'=z$ for every
$y$, so after scaling it and its inverse have bounded derivatives.
The row factors for the symbol multiplied by $W_c$ are
$W_c/(r_c\delta_c)=1$ and $W_c/(r_c l\delta_c)=1/l$.
The normalized coframe and inverse are uniformly bounded, and the
lower order terms remain bounded after the shrink. The symbol
assertion follows since the sum of $V(\xi)V(\xi)^*$ over the
standard cotangent basis in the coframe is $3I$.

Consequently, on $|\zeta'|\le c_1$ with $c_1$ sufficiently small,
\[
 v_{\rm ball}=c_2D_{\rm obs}(z)^{1/d}(|\zeta'|^2-c_1^2)
\]
has $H v_{\rm ball}\asymp c_2 W_c^{-2}D_{\rm obs}(z)^{1/d} I$
when $D_{\rm obs}(z)>0$. By \eqref{eq:wavelower} and
\eqref{eq:waveloweromega},
\[
 \Omega:\operatorname{cof}(H v_{\rm ball})
 \lesssim \lambda_+c_2^d r_c^{-2}W_c^{-2d}D_{\rm obs}(z),
 \qquad
 \mu\gtrsim\lambda_- r_c^{-2}W_c^{-2d}D_{\rm obs}(z).
\]
Thus if $0<c_2^d\le c\lambda_-/\lambda_+$ for sufficiently small
$c$, comparison gives $-u\ge c_1^2c_2D_{\rm obs}(z)^{1/d}$ at
the center, as $u\le0=v_{\rm ball}$ on the sphere. This also holds when the
density vanishes. Integrating over the centers gives
\begin{equation}\label{eq:waveenergy}
 \int_{\rm lower}(-u)\mu\dd V
 \gtrsim \lambda_-c_2\int D_{\rm obs}(z)^q\dd z .
\end{equation}
Indeed $dV\asymp r^{2d}\dd z\dd y\dd\eta\dd^2\tau$,
the $y,\eta$ volume is comparable to $\delta^{2d}$ and
$r^{2d}\delta^{2d}=W^{2d}$. The annulus area cancels $r^{-2}$.

\smallskip\noindent\textit{The upper end.} For $r\asymp R$ write $W_R=(hR)^{1/2}$ and
$K_R(y)=\delta_R^{-d}\exp(-c|y|^2/\delta_R^2)$.
Cauchy--Schwarz with the Gaussian and $\nu(\R^d)\lesssim\ell$ give
\begin{equation}\label{eq:waveupper}
 \mu_0\lesssim\ell (R W_R^2)^{-d}
 e^{-c|\eta|^2/\delta_R^2}(K_R*F)(y),
\end{equation}
since $(h^2r)^{-d}\delta^{2d}=(hr^2)^{-d}$.

Consider any part of the wall at $r\asymp R$,
$|\eta|\le\ell\delta$ where the conormal $N=V(d\rho)$ satisfies
\[
 R|N_0|+|N_{\rm sp}|\lesssim\ell^C,\qquad
 J_\rho=N^*\operatorname{cof}(H\rho)N\gtrsim\ell^{-C}R^{-2}.
\]
Suppose the surface measure given by $\delta(\rho)$ times
coordinate volume in $(b,y,R\eta,T/R,\tau/R)$ has mass
$O(\ell^C)$ at each fixed $y$. Then for $\psi\ge0$ the flux
over this part satisfies
\begin{equation}\label{eq:waveboundary}
 \int_{\rm upper}\delta(\rho)\psi\,
 \frac{(N^*\mathcal A N)^q}{J_\rho^{1/d}}\dd V
 \lesssim\ell^C\|\psi\|_\infty h^{-(d+1)a}\int F^q\dd y .
\end{equation}
Indeed \eqref{eq:waveblocks} and $R\delta_R=W_R=h^{a/2}$
give $N^*\mathcal A N\lesssim\ell^C R^{-2}\mu_0$.
The density of $dV$ in the displayed coordinates is $O(R^{d+3})$.
Thus \eqref{eq:waveupper} leaves the factor
\[
 R^{-2q+2/d}\,R^{d+3}(R W_R^2)^{-dq}
 =W_R^{-2(d+1)}=h^{-(d+1)a},
\]
and $\|K_R*F\|_q\lesssim\|F\|_q$.

\section{The domain and the test function}\label{sec:qwall}

We need a domain on which Proposition~\ref{prop:qdir} applies and
a test whose contribution to the boundary is concentrated at
$r\asymp R$. First we construct a defining function that is strictly
positive under both Hessians. We then use it to perturb a function
of just $T$ and $r$.

\subsection{A defining function with positive lifted Hessian}
Set $D_r=\operatorname{diag}(r^{-1},(1+r^{-1})I_d)$ and denote by
$H_{\rm fl}$ the Cartesian quaternionic Hessian in the moving frame
\eqref{eq:flatcof}. For $\mathcal P=H,H_0$ we have
\begin{equation}\label{eq:qwall-pert}
 \|D_r^{-1}(\mathcal P-H_{\rm fl})F D_r^{-1}\|
     \lesssim h^a\sum_{j=0}^2|\partial^j F| ,
\end{equation}
where the derivatives on the right are in the coordinates
\[
 \log r,\quad \arg\tau,\quad T/(1+r),\quad b,\quad y,\quad (1+r)\eta .
\]
Indeed, center \eqref{eq:zoom} at the evaluation point with
$l=c_0/(1+r_c)$ for both the curved leaf and the flat leaf
$(b_c+T_c(y-y_c),T_c)$. As maps into these coordinates their
first two derivatives are bounded and differ by $O(h^a)$, by
\eqref{eq:lift-fields} and $l(1+r_c)=c_0$. At the center
$E=\operatorname{diag}(1,c_0 I_d)D_r^{-1}$.
The chain rule and Lemma~\ref{lem:lift-coframe} give
\eqref{eq:qwall-pert}, as well as the analogous first derivative
bound for $V$. We use the analytic leaf in this calculation.

Fix $C_g\ge1$, $C_0\ge10(1+C_g)$, and take $b_*>0$ small within
the $b$ chart. With $\tau,P$ regarded as complex variables in
$\mathbb C_{\mathbf k}$, put
\[
 w=T/r,\qquad Q=1+w^2,\qquad G=Q+r^{-2},\qquad
 Z=r\eta,\qquad Y=y+\mathbf k\eta .
\]
Choose $0<\lambda<1/(100(1+C_0^2))$ and integers
$m>10/\lambda$, $k_0>4(1+C_0^2)$. Put $K=\lceil\ell^4\rceil$.
Let $0\le\chi\le1$ be smooth, zero for $r\le1/2$ and one for $r\ge1$.
Define
\begin{align*}
 F_b&=G (|b|/b_*)^{2K},&
 F_Z&=\chi(r)\big(\ell^{12} Q^{1+\lambda}|Z|^2\big)^m,
 \\
 F_T&=\left(\frac{T}{C_0\sqrt{1+r^2}}\right)^{2k_0},&
 F_r&=\frac{(\log r)^2}{100\ell^2}+\frac{r_-^2}{4r^2}
                +\frac{r^2}{R^2},
\end{align*}
and set
\begin{equation}\label{eq:qwall-rho}
 \rho=F_r+F_T+F_b+F_Z+\ell^{-6} Q|Z|^2+\ell^{100}|Y|^2-1 .
\end{equation}
The factor $G$ lies outside the high power in $F_b$ so that the
allowed range of $b$ does not collapse as $r\to0$.

\begin{lemma}\label{lem:qwall}
For $h$ small, $U=\{\rho<0\}$ is smoothly bounded and relatively
compact in the lifted chart. It satisfies
\[
 r_-/2<r<R,\quad |T|<C_0\sqrt{1+r^2},\quad |b|< b_*,
 \quad |Y|<\ell^{-50},\quad (1+r)|\eta|\lesssim\ell^{-6}.
\]
On $\overline U$, all fixed derivatives of $\rho$ in the coordinates
of \eqref{eq:qwall-pert} cost at most powers of $\ell$, and
\begin{equation}\label{eq:qwall-strict}
 H\rho,\ H_0\rho,\ -H(1-\rho)\ \ge\ c\ell^{-6}D_r^2 .
\end{equation}
For $c>0$ sufficiently small, impose
\begin{equation}\label{eq:core}
 |T|\le C_g(1+r),\quad |b|\le b_*/2,\quad
 |Y|\le c\ell^{-50},\quad (1+r)|\eta|\le c\ell^{-6}.
\end{equation}
Then $r_-\le r\le R/2$ lies in $U$. On $R/2\le r\le R$
one has $r\partial_r\rho\ge1/4$ at fixed $T,b,y,\eta$, even
with $2C_g$ and $2c$ in \eqref{eq:core}.
\end{lemma}

\begin{proof}
All summands of $\rho+1$ are nonnegative. For $r\ge1$ the $F_Z$
bound gives $Q^{(1+\lambda)/2}|Z|\le\ell^{-6}$, and for smaller
$r$ use $|\eta|\le\ell^{-50}$. Conversely, in \eqref{eq:core}
on $[r_-,R/2]$,
\[
 F_r\le 1/100+1/4+1/4,\quad F_b\le e^{O(\ell)}2^{-2K},
 \quad F_T\le(\sqrt2 C_g/C_0)^{2k_0}.
\]
The remaining terms are small with $c$, since $Q$ is bounded on the
support of $\chi$ in the cone. On $[R/2,R]$ the same bounds with
enlarged constants give
\[
 r\partial_r\rho\ge \tfrac12-o(1)
    -2k_0(2\sqrt2 C_g/C_0)^{2k_0}-O_{C_0,m}(c^{2m}+c^2).
\]
For boundary regularity apply the Euler field in $(T,b,y,\eta)$
to $\rho$. The result is at least $2(\rho+1-F_r)$. When that
quantity vanishes on the boundary, $F_r=1$ and $\partial_rF_r\ne0$
by strict convexity in $\log r$. For derivatives of $F_b$ use
$F_b\le1$ when $|b|\ge b_*/2$ and exponential smallness otherwise.
The positive-order derivatives of $\log G$ are bounded in the stated
coordinates. For $F_Z$ use the cutoff and for $Q|Z|^2$ use
$(r^2+T^2)|\eta|^2$. This proves the derivative bounds.

It remains to show $H_{\rm fl}\rho\ge c\ell^{-6}D_r^2$.
Indeed $H_{\rm fl}1=0$ and \eqref{eq:qwall-pert} then gives all
three inequalities in \eqref{eq:qwall-strict}. In the remainder
of this proof write $H=H_{\rm fl}$.

\smallskip\noindent\textit{The flat calculation.} Work at $\tau=r$ and $y=0$. A simultaneous
rotation of $\tau,P$ conjugates the quaternion units by a half angle.
At a point with $y=y_0$ replace $X,P$ by $X+y_0T,P+y_0\tau$,
which puts $y-y_0=0$ at the point and expresses the answer in the
required moving coframe. In $|Y|^2$ this shift just adds
a constant to the holomorphic components of the quotient.
Write $\mathcal D_0=\partial_T+\mathbf i\partial_{\Re\tau}
+\mathbf j\partial_{\Im\tau}$, and use $\mathcal D_j$ for the
corresponding derivative in spatial triple $j$. With
$u=1-w\mathbf i$, direct differentiation gives
\[
\begin{array}{c|ccccc}
 &r\mathcal D_0&\mathcal D_j&r^2 H_{00}&r H_{0j}&H_{ss}\\ \hline
 b_i&w\mathbf j Z_i&u\delta_{ij}&0&\mathbf i\delta_{ij}&0\\
 Z_i&0&-\mathbf j\delta_{ij}&-Z_i&\mathbf k\delta_{ij}&0 .
\end{array}
\]
Here $s$ denotes the spatial block, and $H_{ss}$ its restriction. For example
$Z_i=((\Im\tau)\Re P_i-(\Re\tau)\Im P_i)/r$.
To verify the signs write $\tau=u_1+\mathbf k u_2$ and
$P_i=U_i+\mathbf k V_i$. At the point of evaluation $U_i=0$,
$V_i=-Z_i$. Since
$b_i=X_i-T(u_1 U_i+u_2 V_i)/r^2$,
the three nontrivial entries of its ordinary time-space mixed block
are $\partial_T\partial_{U_i}=-1/r$,
$\partial_{u_1}\partial_{U_i}=T/r^2$ and
$\partial_{u_2}\partial_{V_i}=-T/r^2$. In $H_{0i}$ these are
multiplied by $-\mathbf i,1,1$, respectively. For $Z_i$ the
only such entry is $\partial_{u_2}\partial_{U_i}=1/r$,
multiplied by $-\mathbf j\mathbf i=\mathbf k$.
For any scalar function of $T,r$ the only Hessian entry is
$H_{00}=\partial_T^2+\partial_r^2+r^{-1}\partial_r$
acting on the function. In particular on functions of $w$ we have
$r^2H_{00}=\mathcal L=Q\partial_w^2+w\partial_w$.

\smallskip\noindent\textit{The $b$ cutoff.} Put $p=r\mathcal D_0\log G$, $B=|b|^2$ and
$M=I+2(K-1)bb^{\mathsf T}/B$. For $B>0$ the entries of
$H F_b/F_b$ are
\begin{align*}
 r^2 H_{00}F_b/F_b &=r^2 H_{00}G/G+
     (2K/B)w^2 Z^{\mathsf T}M Z,\\
 r H_{0s}F_b/F_b &=(2K/B)
 \big[(\mathbf i+p\bar u)b^{\mathsf T}
                  +w\mathbf j\bar u Z^{\mathsf T}M\big],\\
 H_{ss} F_b/F_b &=(2K/B)Q M .
\end{align*}
The two quaternion coefficients in the middle line lie respectively
in the orthogonal real planes spanned by $1,\mathbf i$ and by
$\mathbf j,\mathbf k$. Hence their real cross term vanishes upon
forming the Schur complement. The $Z$ terms cancel exactly.
Multiplying the Schur complement by $r^2/F_b$ gives
\[
 r^2 H_{00}\log G
 -\frac{2K}{Q(2K-1)}\big(1+2\Im_{\mathbf i}(p\bar u)\big)
 -\frac{|p|^2}{2K-1}.
\]
Indeed $M^{-1}b=b/(2K-1)$. With $A_*=1+r^2+T^2$ one has
\[
 \Im_{\mathbf i}(p\bar u)=-2/A_*,\qquad
 |p|\le 4,\qquad
 r^2H_{00}\log G=2r^2/A_*+4r^2/A_*^2 .
\]
Since $2r^2/A_*=2(1-1/A_*)/Q$, the displayed Schur
complement after scaling is at least $-16/(2K-1)$. Therefore
$HF_b\ge -16F_b((2K-1)r^2)^{-1}E_{00}$, where
$E_{00}=\operatorname{diag}(1,0,\ldots,0)$. The same bound holds
at $b=0$ by continuity.

\smallskip\noindent\textit{The $\eta$ cutoff.} For $Z\ne0$ and $F=\exp(m f(w))|Z|^{2m}$, the table gives
\begin{align*}
 r^2H_{00}F/F&=m\mathcal Lf+m^2 Q(f')^2-2m,\\
 rH_{0s}F/F&=\frac{2m}{|Z|^2}
  \big[mf'\mathbf j+(1-mwf')\mathbf k\big]Z^{\mathsf T},\\
 H_{ss}F/F&=\frac{2m}{|Z|^2}
  \left(I+2(m-1)\frac{ZZ^{\mathsf T}}{|Z|^2}\right).
\end{align*}
For $f=(1+\lambda)\log Q$ the Schur complement multiplied by
$r^2/(m F)$ equals
\[
 \mathcal Lf-2+\frac{4mwf'-2-mQ(f')^2}{2m-1}
 =\frac{2\lambda(1-\lambda w^2)}{Q}
  -\frac{2+2\lambda^2 w^2}{(2m-1)Q}.
\]
For $r\ge1/2$, $|T|\le C_0\sqrt{1+r^2}$, one has
$w^2\le5C_0^2$. Thus $\lambda w^2\le1/20$, and $m>10/\lambda$
makes the displayed expression positive.
It follows that $HF_Z\ge0$ for $r\ge1$, also at $Z=0$ by
continuity. On the transition interval $1/2\le r\le1$ the
normalized derivatives up to order two of $F_Z$ are
$O(\ell^{12m-50(2m-2)})$ since $|\eta|\le\ell^{-50}$.
Hence $HF_Z\ge-O(\ell^{-20})D_r^2$ everywhere on $\overline U$.

Taking $m=1$, $f=\log Q$ in the entries for $F$ shows that
the lower spatial block of $H(Q|Z|^2)$ is $2Q I$,
the mixed row is $O(Q|Z|/r)$, and the time entry is
$O(Q|Z|^2/r^2)$. Completing the square using half the spatial
block yields
\[
 H(Q|Z|^2)\ge \operatorname{diag}(-C Q|Z|^2/r^2,Q I).
\]
On the domain $Q|Z|^2\lesssim \ell^{-12}$ by the size bounds.

\smallskip\noindent\textit{Completing the estimate.} The holomorphic quotient $Y=-P/\tau$ has real and imaginary
parts with zero quaternionic Hessian. Indeed the diagonal blocks
are ordinary two-variable Laplacians and the two coefficients
in every mixed block vanish by the Cauchy--Riemann equations.
Thus $H|Y|^2\ge0$ by the product rule. Its spatial block is
$4r^{-2}I$, its time entry is $4|\eta|^2/r^2$, and its mixed
block is $O(|\eta|/r^2)$. Retain $\ell^{-6}H|Y|^2$ and
discard the remaining nonnegative quotient term. Completing the
square gives
\[
 \ell^{-6}H|Y|^2\ge \ell^{-6}r^{-2}
        \operatorname{diag}(-C|\eta|^2,2I).
\]
Also $HF_r\ge (50r^2\ell^2)^{-1}E_{00}$. At $T\ne0$,
\[
 H_{00}F_T/F_T=\frac{2k_0(2k_0-1)}{T^2}
             +\frac{4k_0(k_0r^2-1)}{(1+r^2)^2}\ge0
\]
on the given cone by the choice of $k_0$. Indeed the first term is at least
$2k_0(2k_0-1)/(C_0^2(1+r^2))$, while a negative second term
has size at most $4k_0/(1+r^2)^2$. Continuity covers
$T=0$. Combining the estimates, the negative time coefficient
is at most $O(\ell^{-4})/r^2$ and the radial cutoff costs
$O(\ell^{-20})D_r^2$. These bounds give
the required lower bound, since $Q+2r^{-2}\gtrsim (1+r^{-1})^2$.
\end{proof}

\subsection{A test supported away from the lower boundary}

We construct $\psi$ with $\Omega=H_0\psi>0$. Its main term vanishes
at the small boundary and outside a narrower cone in $T$. A small
positive correction keeps $\Omega$ positive definite throughout.
Take
\[
 \beta=a/10,\qquad \kappa=\beta^2/100,\qquad
 C_g=1+\sinh(1/\sqrt\kappa),\qquad L=6d+20
\]
and use these constants in the preceding construction. Put
\[
 \xi=\operatorname{arsinh}\!\left(\frac{T}{1+r}\right),\qquad
 P_0=r^\beta(1-\kappa\xi^2),\qquad
 v=P_0-(2r_-)^\beta+h^{2\beta}\rho .
\]
Choose a smooth nondecreasing $\chi_1$ equal to zero on $(-\infty,0]$
and one on $[1,\infty)$. Define
\[
 p(t)=\int_0^t\chi_1(s/h^{2\beta})\dd s,\qquad
 \psi=p(v)+h^L(2+\rho).
\]
In particular $p$ is smooth, convex and nondecreasing, and
$0\le p(t)\le t_+p'(t)$.

\begin{lemma}\label{lem:test}
On $\overline U$ we have $0<\psi\lesssim_a h^{-\beta}$ and
\begin{equation}\label{eq:omin}
 \Omega\ge c_a \ell^{-6}\big(h^{2\beta}p'(v)+h^L\big)D_r^2 .
\end{equation}
The term $p(v)$ vanishes unless $r>2r_-$ and $|T|<C_g(1+r)$.
For some fixed $C_a>2$, on a slight enlargement of
$C_a r_-\le r\le2C_a r_-$, $|T|\le1$, we have
\begin{equation}\label{eq:loweromega}
 h^{3\beta} r^{-2}I\le\Omega\le r^{-2}I .
\end{equation}
\end{lemma}

\begin{proof}
The support and size bounds follow from $-1\le\rho\le0$.
The only possibly nonzero entry of $H_{\rm fl}P_0$ is the first
diagonal entry. With $s=r/(1+r)$, multiplication of that entry by
$r^{2-\beta}$ gives
\[
 \beta^2(1-\kappa\xi^2)-2\kappa s^2+
 2\kappa(s-s^2+2\beta s)\xi\tanh\xi .
\]
It is nonnegative wherever $v>0$. For $|\xi|\le2/\beta$ the first
term dominates $2\kappa$. For larger $|\xi|$ the first term is
nonnegative and the last dominates $2\kappa s^2$.
The normalized derivatives of $P_0$ through order two are
$O_a(h^{-\beta})$. Since $a-\beta>2\beta$, \eqref{eq:qwall-pert}
and \eqref{eq:qwall-strict} give
$H_0v\ge c_a h^{2\beta}\ell^{-6} D_r^2$ on $v>0$.
Now use
\[
 H_0p(v)=p'(v)H_0v+p''(v)V(dv)V(dv)^*
\]
to obtain \eqref{eq:omin}.

Choose $C_a$ large enough that $v\asymp_a r^\beta$ on the stated
enlarged annulus. There $r^\beta\gg h^{2\beta}$, so $p'(v)=1$
and $p''(v)=0$. Hence \eqref{eq:omin} gives the lower bound.
The upper bound follows from the normalized derivative estimates
$O_a(r^\beta+h^{2\beta}\ell^C)=o(1)$ for $v$ through order two
and $D_r\asymp r^{-1}I$ there.
\end{proof}

\section{Proof of the critical estimate}\label{sec:closing}

We first specify the local estimate that suffices. Fix $0<a<1/20$
and put
\[
 h_0=h^{1+2a},\qquad \nu_0=h^a,\qquad
 \delta_-=h^{a/2},\qquad r_-=h^{1-a},\qquad R=1/r_- .
\]
Choose the constants of Section~\ref{sec:qwall} and then
$c_0>0$ small enough for the coframe estimates and $2c_0<b_*/2$.
Use the wave estimates with error exponent $L=6d+20$, fixing the
modulation exponent $m_\nu$ and the number of integrations by parts
accordingly. Next choose the jet order in Lemma~\ref{lem:jets} to
make the errors from replacing leaves $O(h^2)$ through order five
in the scaled coordinates. The oscillatory phase itself remains
smooth and unchanged by this approximation. All these choices are
independent of $h$.

\subsection{Localization}
After a fixed partition of unity, split the product patch into at
most $C_a h^{-3(2d+1)a/2}$ boxes of side $c_a\nu_0\delta_-$.
Use indicators on the input and restrict the output norm to the
observation box. At its center use Section~\ref{sec:realize}, with
the central label translated to zero, and use $(b,T)$ at that label
as output coordinates. Scale both $b$ and $y$ by $\nu_0$, keeping
$T$ unchanged. More explicitly, after the input gauge in that
section, the new phase is
\[
 \nu_0^{-2}\big(\phi(z,\nu_0 y)-\phi(z,0)\big),
 \qquad z=z(\nu_0 b,T).
\]
The subtracted term produces a unimodular factor in the output.
In these variables the label derivative of the new phase is exactly
the scaled intercept at $y$. Its dependence on the output is the
leaf flow of \eqref{eq:lift-fields} in the scaled coordinates.
This flow and its inverse have uniform smooth bounds on the physical
patch where $T$ is bounded. Thus the phase differences and the
amplitude have all the bounds used in Section~\ref{sec:qwave}.
The extension to large $T$ uses only the fields.

The factor $h_0^{-d/2}\nu_0^d$ is $h^{-d/2}$, and the input and
output measures both acquire factors comparable to $\nu_0^d$.
We now work entirely in the rescaled coordinates. By taking $c_a$
small we have $|T|\le1$, $|\phi_y|\le c_0/4$ on the observation
box and twice the input ball, whose center is $p_0=0$ and radius
is $O_a(\delta_-)$. Normalize the input $f^\circ$ to have
$L^{2q}$ norm one, and apply the frequency localization in
Section~\ref{sec:qwave}. In its notation $\int F^q\lesssim1$ and
$D_{\rm obs}$ is the squared modulus of the resulting integral.
It suffices to prove
\begin{equation}\label{eq:localgoal}
 \int D_{\rm obs}^q\dd z\lesssim_a h^{-(d+4)a}
\end{equation}
on the observation box. The frequency localization error is
$O_a(h^L)$.

\subsection{The interior energy}
Use the current $\mathcal A$ of \eqref{eq:wavegram} and
$\Omega=H_0\psi$ of Lemma~\ref{lem:test}. Write
\[
 \mu=\mathcal A:\Omega,\qquad
 \mathcal A_\iota=\mathcal A+\iota I,\qquad
 \mu_\iota=\mathcal A_\iota:\Omega,\qquad 0<\iota\le1 .
\]
By \eqref{eq:qwall-strict}, Proposition~\ref{prop:qdir} applies
with $e=1-\rho$ and right hand side $\mu_\iota$. Denote its
solution by $u_\iota$ and put $\mathcal I_\iota=\int_U(-u_\iota)\mu\dd V$.

We claim
\begin{equation}\label{eq:concreteenergy}
 h^a\int D_{\rm obs}^q\dd z\ \lesssim_a\ \mathcal I_\iota .
\end{equation}
Use the lower annulus in \eqref{eq:loweromega}. The balls
\eqref{eq:wavemicro} at $|y|+|\eta|\lesssim\delta$ lie in the
enlarged annulus and in $U$. Indeed their displacements in
$z,\tau$ are $O(W_c)$ with $W_c/r_c=\delta_c=o(1)$, and those
in $y,\eta$ are $O(\delta_c)$. The bounds \eqref{eq:core}
therefore hold with room to spare. Use
$\lambda_-=h^{3\beta}$, $\lambda_+=1$ and $c_2=c h^{3\beta/d}$
in \eqref{eq:waveenergy}, permissible since $\mu_\iota\ge\mu$.
This proves \eqref{eq:concreteenergy} as $3\beta(1+1/d)<a$.

For an upper bound we first record that
\begin{equation}\label{eq:crude}
 \|\mathcal A\|_\infty\lesssim_a\ell h^{-3d},\qquad
 h^{-6}\rho\le u_\iota\le0,\qquad
 \operatorname{Vol}(U)\lesssim_a h^{-2d-3}.
\end{equation}
The first follows from \eqref{eq:wavegram}, $r\ge h/2$,
$\|f\|_1\lesssim1$ and the total modulation mass, and the last
from $dV\asymp r^{2d}\dd T\dd^2\tau\dd b\dd y\dd\eta$.
Since $D_r^2\ge h^2 I$, \eqref{eq:qwall-strict} yields
\[
 \operatorname{cof}(h^{-6}H\rho)
 \ge c_a\ell^{-6d}h^{-4d} I\ge\mathcal A_\iota .
\]
Contracting with $\Omega$ and applying comparison gives the middle
bound.

Apply \eqref{eq:qdir-energy} to $\mathcal A_\iota$. We obtain
\begin{equation}\label{eq:absorption}
 \frac1q\mathcal I_\iota
 \le\int_U(-u_\iota)|H^*(\psi\mathcal A)-\mu|\dd V
       +\mathcal B(\psi,\mathcal A)+o_{\iota\to0}(1).
\end{equation}
Here $h$ is fixed. Indeed the boundary integral is continuous in
$\iota$ since $J_\rho>0$ on the compact boundary. The extra interior
cost is at most
$\iota h^{-6}\int_U(|H^*(\psi I)|+\operatorname{tr}\Omega)\dd V$.
We will only take a limit after eliminating the potential from
the estimate.

On $|\eta|\le\ell\delta$,
\[
 |\psi|+|D_{\rm sc}\psi|\lesssim_a
 \ell^C\big(h^{-\beta}p'(v)+h^L\big).
\]
In fact $p(v)\le v_+p'(v)$. Under \eqref{eq:wavecoords} the
derivatives of $b$ in the scaled label directions have size
$O_a(\delta_c+W_c)$, by the leaf equations. The derivatives of
$(1+r)\eta$ and $T/(1+r)$ are bounded there as well. Hence the
normalized bounds for $\rho,P_0$ give the displayed estimate.
On the other hand, by positivity and \eqref{eq:omin},
\[
 \mu\ge c_a\ell^{-6}\big(h^{2\beta}p'(v)+h^L\big)r^{-2}\mu_0 .
\]
Combining these inequalities with \eqref{eq:waveadj} gives
\[
 |H^*(\psi\mathcal A)-\mu|
 \lesssim_a h^{a-3\beta}\ell^C\mu+h^{L-3}.
\]
Indeed $r^{-2}\lesssim h^{-2}$ and $p'\le1$.
Outside this region the Gaussian absorbs every fixed polynomial
loss in the coefficients and derivatives. Since $a-3\beta>0$,
the first term can be absorbed into the left side of
\eqref{eq:absorption}. By \eqref{eq:crude} the second costs
$O_a(h^{L-2d-12})$. In particular
\begin{equation}\label{eq:energy-flux}
 \mathcal I_\iota\lesssim_a
   \mathcal B(\psi,\mathcal A)+h+o_{\iota\to0}(1).
\end{equation}

\subsection{The boundary integral}
First we give a bound on the full boundary that does not require
an estimate from below on any individual component of $N$.
Define the real contravariant tensor $g$ by
$g(\xi,\xi)=|V(\xi)|^2$. The divergence theorem gives
\[
 \int_U\delta(\rho)|N|^2\dd V
 =\int_U\operatorname{div}_{dV}(g\,d\rho)\dd V
 \lesssim_a\ell^C h^{-2d-5}.
\]
To see the bound, use \eqref{eq:zoom} with $l=c_0/(1+r_c)$ at
each point. The normalized dual fields and the logarithmic
derivatives of the normalized density are bounded through first
order. The tensor $g$ is the sum of squares of these fields with
constant row factors $E_{ii}^{-2}\lesssim_a h^{-2}$.
The first two derivatives of $\rho$ cost at most $\ell^C$, so the
claim follows from \eqref{eq:crude}.

By \eqref{eq:qwall-strict}, $J_\rho\gtrsim_a(\ell^{-6}h^2)^d|N|^2$.
Since $2q-2/d=2$, it follows that
\[
 \frac{(N^*\mathcal A N)^q}{J_\rho^{1/d}}
 \lesssim_a\ell^6h^{-2}\|\mathcal A\|^q|N|^2 .
\]
Thus the contribution of $h^L(2+\rho)$ to the flux is at most
$C_a\ell^C h^{L-5d-10}=O_a(h)$ by \eqref{eq:crude}. Wherever
$\|\mathcal A\|\lesssim_a h^L$, the same estimate with
$\|\psi\|_\infty\lesssim_a h^{-\beta}$ gives
$O_a(\ell^C h^{Lq-2d-7-\beta})=O_a(h)$.

By Section~\ref{sec:qwave} and Lemma~\ref{lem:test}, it remains
to consider $p(v)$ on the boundary where
\[
 r>2r_-,\quad |T|\le C_g(1+r),\quad |b|\le b_*/2,\quad
 |y|\lesssim_a\ell\delta_-,\quad |\eta|\le\ell\delta .
\]
Here $(1+r)|\eta|\lesssim\ell h^{a/2}$, so \eqref{eq:core}
forces $R/2<r<R$. For each fixed $T,b,y,\eta,\arg\tau$ there is
at most one contributing radius. Indeed if there is one, the
enlarged bounds of Lemma~\ref{lem:qwall} hold on $[R/2,R]$,
so $r\partial_r\rho\ge1/4$ throughout. In the scaled coordinates
of \eqref{eq:waveboundary}, integration in $r/R$ against the
surface delta therefore costs $O(1)$ and all other variables
are bounded.

The first derivative estimate accompanying \eqref{eq:qwall-pert}
gives $R|N_0|+|N_{\rm sp}|\lesssim_a\ell^C$.
In addition $|N_0|\gtrsim R^{-1}$. In the flat frame
\eqref{eq:flatcof} the temporal radial vector is
$\partial_r-r^{-1}\eta\cdot\partial_\eta$ at fixed $T,b,y$.
The adjustment to $r\partial_r\rho$ is $O_a(\ell^C R|\eta|)=o(1)$,
and the scaled perturbation of the vector costs $O_a(h^a\ell^C)$.
Compressing the lower bound \eqref{eq:qwall-strict} to $N^\perp$
now gives $J_\rho\gtrsim_a\ell^{-6d}R^{-2}$, since the first
cofactor of $D_r^2$ is at least one. Thus \eqref{eq:waveboundary}
applies and gives
\[
 \mathcal B(\psi,\mathcal A)
 \lesssim_a \ell^C h^{-\beta-(d+1)a}\int F^q\dd y+O_a(h).
\]
Combining this with \eqref{eq:concreteenergy} and
\eqref{eq:energy-flux} and then sending $\iota$ to zero yields
\[
 h^a\int D_{\rm obs}^q\dd z
 \lesssim_a\ell^C h^{-\beta-(d+1)a}+O_a(h).
\]
As $\beta=a/10$, this proves \eqref{eq:localgoal}.

\subsection{Summing the boxes}
Taking the $2q$-th root of \eqref{eq:localgoal} and using the
triangle inequality over the boxes bounds the operator norm in
\eqref{eq:main} by
\[
 C_a h^{-a[3(2d+1)/2+(d+4)/(2q)]}
 \le C_a h_0^{-(4d+6)a/(1+2a)} .
\]
Take $a<\min(1/20,\eps/(4d+6))$. For $h_0$ bounded away from
zero the result follows directly by H\"older's inequality.
On compact smooth families the initial charts can be chosen from
a finite cover with uniform rank and curvature bounds. All
subsequent choices require only finitely many derivative bounds
for this $a$. This completes the proof of Theorem~\ref{main}.
\hfill$\square$

\section{Consequences}\label{sec:consequences}

\subsection{Removal of the power loss}
\begin{proof}[Proof of Corollary~\ref{cor:interior}]
It suffices by \cite[Section~12, (12.1)--(12.2)]{GHI} to show
that for every amplitude supported in a sufficiently small product
patch, every ball $B(x_0,R)$ with $1\le R\le\lambda$ and
every $p\ge\pc$,
\[
 \|T^\lambda f\|_{L^p(B(x_0,R))}
 \lesssim_{\eps,p} R^\eps\|f\|_p .
\]
By interpolation with the trivial $L^\infty$ bound it suffices to
take $p=\pc$. If $R/\lambda$ is bounded below this is
Theorem~\ref{main}. Otherwise put $s=R/\lambda$, $z_0=x_0/\lambda$
and discard balls missing the support. With $x=x_0+Rw$ the new
phase at frequency $R$ is
\[
 \phi_{z_0,s}(w,y)
 =\frac{\phi(z_0+sw,y)-\phi(z_0,y)}s
 =\int_0^1 w\cdot\phi_z(z_0+tsw,y)\dd t .
\]
The subtracted term is absorbed into $f$. Multiply the amplitude
$a_0(z_0+sw,y)$ by a fixed smooth cutoff equal to one on $|w|\le1$
and supported on $|w|\le2$.

These phases and amplitudes range over a compact smooth family,
including $s=0$, on a common enlargement of the patch in $(w,y)$.
Indeed $D_w(\phi_{z_0,s})_y=(D_z\phi_y)(z_0+sw,y)$.
Use the field $D_s$ in $w$ with the coefficients of $D$ evaluated
at $(z_0+sw,y)$. Then
\[
 D_s(\phi_{z_0,s})_{yy}=(D\phi_{yy})(z_0+sw,y),\qquad
 D_s^2(\phi_{z_0,s})_{yy}=s(D^2\phi_{yy})(z_0+sw,y).
\]
These formulas extend continuously to $s=0$, proving the uniform
hypotheses. Apply \eqref{eq:main} with $h_0=1/R$ and use
$R^{n/\pc}=R^{d/2}$ to obtain the required bound.
\end{proof}

\subsection{A square function for quadratic waves}
Work on a fixed product chart. Let $0<\gamma\le1$ and take
$\gamma$-separated centers $y_\theta$ with the enlarged cubes
$y_\theta+\gamma[-3,3]^d$ in the input chart. At fixed $y_\theta$
use the coordinates of Section~\ref{sec:realize}, denoted here by
$(w_\theta,s_\theta)$, so that
\[
 w_\theta(z)=\phi_y(z,y_\theta),\qquad
 \phi_{yy}(z,y_\theta)=A_\theta(w_\theta)+s_\theta B_\theta(w_\theta).
\]
Use a compact observation patch with the coordinates defined on
a fixed enlargement. Set $w_m=\gamma m$ for $m\in\mathbb Z^d$ and
retain cells meeting the patch, with $w_m$ in the enlarged chart.
For $Q=[-2,2]^d$ put
\[
 D_{\theta m}=\{z: |w_\theta(z)-w_m|_\infty\le\gamma/2\},
 \qquad X_{\theta m}(z)=(w_\theta(z)-w_m)/\gamma
\]
and define
\[
 E_{\theta m}g(z)=\mathbf1_{D_{\theta m}}(z)\gamma^{-d/2}
 \int_Q e^{i(X_{\theta m}(z)\cdot u+
           s_\theta(z) B_\theta(w_m)[u,u]/2)/\gamma}g(u)\dd u .
\]

\begin{corollary}\label{equiv}
For arbitrary inputs $g_{\theta m}$ on $Q$ and every $\eps>0$,
\begin{equation}\label{target}
 \int\Big(\sum_{\theta,m}|E_{\theta m}g_{\theta m}|^2\Big)^q\dd z
 \lesssim_\eps\gamma^{d-\eps}
 \sum_\theta\int_Q\Big(\sum_m |g_{\theta m}(u)|^2\Big)^q\dd u ,
\end{equation}
where the integral on the left is over the observation patch.
\end{corollary}

\begin{proof}
Take $h_0=\gamma^3$ and choose an amplitude equal to one on the
relevant compact sets. Apply Theorem~\ref{main} with loss
$\eps/(6q)$ to a sum with independent random signs of the inputs
\[
 f_{\theta m}(y_\theta+\gamma u)=
 e^{-i(\gamma w_m\cdot u+\gamma^2 A_\theta(w_m)[u,u]/2)/h_0}
 g_{\theta m}(u)
\]
extended by zero. Khintchine's inequality gives the vector estimate
after taking the $2q$-th power and expectation. Bounded overlap in
$\theta$ and the change of variables give the right hand side of
\eqref{target}, with $\gamma^d$ from measure and $\gamma^{-\eps}$
from the loss.

Restrict each output to $D_{\theta m}$. The normalization is
$h_0^{-d/2}\gamma^d=\gamma^{-d/2}$. Taylor expansion gives the
kernel of $E_{\theta m}$ times a phase independent of $u$ and
a factor $e^{iR_{\theta m}(z,u)}$ whose fixed $u$ derivatives
are uniformly bounded on a slightly larger cube. Indeed the
quadratic coefficient varies by $O(\gamma)$ on the cell and the
cubic remainder is $O(\gamma^3)$ before division by $h_0$.
Expand the inverse factor, with a cutoff equal to one on $Q$, in a
Fourier series on the larger cube. The coefficients are bounded
uniformly in $\theta,m,z$ by $C_N(1+|k|)^{-N}$ at mode $k$.
For each mode the input modulation preserves the right hand side.
Summing the bounds by Minkowski in $L^{2q}(\ell^2)$ proves the result.
\end{proof}

\end{document}